\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage{tikz}
\usetikzlibrary{positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{maintheorem}{Theorem}
\sharedtheorem{maincorollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{assumption}{Assumption}
\sharedtheorem{example}{Example}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{maincorollary}{Corollary}{Corollaries}
\crefname{appendix}{Appendix}{Appendices}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Cd}{\mathbb{C}^2_{\mathrm{d}}}
\newcommand{\Cr}{\mathbb{C}^2_{\mathrm{r}}}
\newcommand{\PPd}{\mathbb{P}^2_{\mathrm{d}}}
\newcommand{\PPr}{\mathbb{P}^2_{\mathrm{r}}}
\newcommand{\tX}{\widetilde{X}}
\newcommand{\tL}{\widetilde{L}}

\newcommand{\tD}{\widetilde{D}}
\newcommand{\hX}{\widehat{X}}
\newcommand{\hL}{\widehat{L}}
\newcommand{\hf}{\hat{f}}

\DeclareMathOperator{\Pic}{Pic}

\newcommand{\gR}{\gamma_R}
\newcommand{\gD}{\gamma_D}
\newcommand{\gQ}{\gamma_Q}
\newcommand{\gtwo}{\gamma_2}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\newcommand{\OBbranch}{2.1}          %
\newcommand{\OBnonproper}{2.6}       %
\newcommand{\OBpairs}{2.2}           %
\newcommand{\OBrange}{2.3}           %
\newcommand{\OBcompactification}{2.4} %
\newcommand{\OBnormalized}{2.8}      %
\newcommand{\OBclass}{2.9}           %
\newcommand{\OBshape}{2.10}           %
\newcommand{\OBneighborhoods}{5.7}  %
\newcommand{\OBcanonical}{5.11}      %
\newcommand{\OBshapeprop}{5.12}      %
\newcommand{\OBdata}{5.17}           %
\newcommand{\OBrelations}{6.1}      %
\newcommand{\OBrangerel}{4.6}        %
\newcommand{\OBdet}{3.1}             %
\newcommand{\OBcommon}{3.9}          %
\newcommand{\OBtoricstep}{4.1}       %
\newcommand{\OBminsub}{4.2}          %
\newcommand{\OBfans}{4.3}            %
\newcommand{\OBfirststage}{4.4}      %
\newcommand{\OBsecondstage}{4.5}     %
\newcommand{\OBtoric}{5.6}           %
\newcommand{\OBnaming}{5.20}         %
\newcommand{\OBdegrees}{8.2}        %
\newcommand{\OBcoordinates}{8.1}    %
\newcommand{\OBnames}{3}           %
\newcommand{\OBsecDegree}{9}         %
\newcommand{\OBcorDegree}{1.3}       %
\newcommand{\OBnotation}{1.3}        %
\newcommand{\OBtrees}{2.1}           %

\title[An elliptic obstruction for Orevkov maps]{An elliptic obstruction for Orevkov maps with the
data $\mathfrak S(e)$, $e\equiv1\pmod3$}
\author{Ryosuke Adachi}
\date{December 10, 2026}

\begin{document}

\begin{abstract}
Orevkov maps are possible counterexamples to the plane Jacobian conjecture of the kind that
Orevkov considered. A companion paper proves the relations that Orevkov stated between the
numerical data of these Keller maps. We consider an infinite series of solutions of the
relations, of topological degree $9e$ for the positive integers $e$ prime to $3$. We show that no
Orevkov map $F=(P,Q)$ has these data when $e\equiv1\pmod3$. In the proof,
$Q$ defines an elliptic fibration on a rational surface, with a fiber of type $\mathrm{IV}^*$ and
three sections.
A plane model of this fibration gives a normal form of the curve of the critical points of $(P,Q)$ on the elliptic surface, and the
Jacobian equation has no solution with this normal form when $e\equiv1\pmod3$. For $e=1$, the degrees are $(\deg P,\deg Q)=(64,48)$ in suitable coordinates,
and such Keller maps were excluded by Moh and by Guccione, Guccione and Valqui. Our proof
does not use the degrees.
For $e\ge4$, the result is new. With the companion paper, it shows without these earlier results that every Orevkov map
has topological degree at least $10$. The argument from the normal form on is formalized in
Lean~4.
\end{abstract}

\maketitle
\enlargethispage{2pt}
{\hypersetup{linkcolor=black}\tableofcontents}

\section{Introduction}\label{sec:intro}

A \emph{Keller map} is a polynomial map from a complex affine space to itself whose Jacobian
determinant is a non-zero constant. The Jacobian conjecture asserts that every Keller map is injective
\cite{BCW1982,vandenEssen2000,Keller1939}. In 2026, Alp\"oge gave a Keller map $\C^3\to\C^3$
that is not injective \cite{AlpogeX}. Its products with identity maps show that the conjecture is
false in every dimension at least three. The case of dimension two, the plane Jacobian
conjecture, remains open.

This paper continues \cite{PaperI} on possible counterexamples in the plane, that is,
non-injective Keller maps $F=(P,Q)\colon\Cd\to\Cr$, where the domain $\Cd$ and the range $\Cr$
are two copies of $\C^2$. We write $N$ for the topological degree of $F$.
Orevkov \cite[\S2.4]{Orevkov2001} considered the maps with one dicritical component whose
branch curve has one place at infinity and two characteristic pairs there.
A dicritical component is a curve at infinity of a compactification of the domain to which $F$
extends whose image is a curve not contained in the boundary of the compactification of the range. The branch curve is the union of the images of the
dicritical components in the range \textup{(}\cref{subsec:range}\textup{)}.
Under one more condition, that exactly one curve at infinity of the domain is mapped onto a
certain curve $L_1$ of the boundary of the range, these are the \emph{Orevkov maps}
\textup{(}\cref{ass:class}\textup{)}. Orevkov stated the shape of the boundary of a
compactification of the domain and relations between numbers attached to its curves, the
\emph{numerical data} \textup{(}\cref{def:data}\textup{)}. The paper \cite{PaperI} proves both
\textup{(}\cref{prop:shape,prop:relations}\textup{)}.

\subsection{Results}

The relations have an infinite series of solutions, the data $\mathfrak S(e)$ for the positive
integers $e$ prime to $3$ \textup{(}\cref{def:series}\textup{)}. They have $N=9e$.
An Orevkov map with these data is ramified with index $2$ along its dicritical component and maps it birationally onto
the closure of $D$, and the twigs of the boundary of the range at $L_1$ have determinants $3$ and
$4e$. In
coordinates of the domain in which $P$ has two points at infinity, an Orevkov map with the data
$\mathfrak S(e)$ has the degrees $(\deg P,\deg Q)=(16e(3e+1),12(3e+1))$
\cite[Theorem~\OBcoordinates\,(c) and Proposition~\OBdegrees]{PaperI}, which are $(64,48)$ for $e=1$. For $e=1$, they are the
only numerical data of an Orevkov map with $N\le9$ \cite[\S\OBsecDegree]{PaperI}.

\begin{maintheorem}\label{thm:main}
Let $e$ be a positive integer with $e\equiv1\pmod3$. No Orevkov map has the data
$\mathfrak S(e)$.
\end{maintheorem}

The proof starts from the minimal compactification, a compactification of the domain that depends
only on $F$ \textup{(}\cref{def:normalized}\textup{)}. It contracts this compactification to a
rational surface on which $Q$ defines an elliptic fibration with a fiber of type $\mathrm{IV}^*$
and three sections. This surface contracts further to a projective plane, its plane model
\textup{(}\cref{prop:plane}\textup{)}. The \emph{Jacobian equation} is the condition that the
Jacobian determinant of $(P,Q)$ is a non-zero constant, written in affine coordinates of the plane
model as \eqref{eq:J}. A parity argument compares the parts of the Jacobian
equation that are even and odd in one of these coordinates. This argument and two residues, computed
from the leading terms of the Jacobian equation, give a contradiction for $e\equiv1\pmod3$.
The
residues are those of rational differential forms on the line at infinity of the plane model, at
the two points onto which two of the sections are contracted \textup{(}\cref{sec:residues}\textup{)}.
Every step except the residues also holds for $e\equiv2\pmod3$. For these $e$, the number $(4e-1)/3$ is
not an integer, so the differential forms whose residues the proof computes are not rational, and
the residues give no equation \textup{(}\cref{sec:open}\textup{)}.
The algebraic part of the proof, \cref{sec:parity}, starts from the normal form of the critical curve, the curve
of the critical points of $(P,Q)$ on the elliptic surface \textup{(}\cref{subsec:config-C}\textup{)}.
This part is also proved in Lean \textup{(}\cref{sec:computations}\textup{)}.

For $e=1$, \cref{thm:main} and the enumeration of \cite[\S\OBsecDegree]{PaperI}, which is proved in
Lean, show that every Orevkov map has topological degree at least $10$.
This is \cite[Corollary~\OBcorDegree]{PaperI}, whose proof there rests on the earlier results on
the degrees $(64,48)$. For $e=1$, \cref{thm:main} is not a new fact about Keller maps
\textup{(}\cref{subsec:earlier}\textup{)}, but its proof uses neither the degrees nor a computer
calculation. For $e\ge4$, \cref{thm:main} is new \textup{(}\cref{subsec:earlier}\textup{)}. The new
ingredients are the contraction to a fiber of type $\mathrm{IV}^*$ with three sections and the
parity argument, which work for all $e\equiv1\pmod3$.

\subsection{Relation to earlier work}\label{subsec:earlier}

Moh's result covers all degrees up to $100$ \cite[p.~211]{Moh1983}. For $(64,48)$, his
Appendix~II prints a reduction of the number of unknown coefficients, but not the computation
that completes it \cite[pp.~207--209]{Moh1983}.
Guccione, Guccione and Valqui reduce Keller maps of these degrees to the normal form of \cite[Theorem~8.12]{GGV}, of
degrees $4$ and $3$, which has the shape of ours for $e=1$
\textup{(}\cref{rem:ggv}\textup{)}. They solve the resulting differential equation by a computer
calculation in a few cases of low degree, which include the case of these degrees, but not in
general \cite[\S3.5]{VGG2013}.
The proof of \.Zo\l\k{a}dek's result that covers this case \cite[Theorem~4.16]{Zoladek2008} has a
gap \cite[Introduction and \S7]{GGV}.
Heitmann observed that the general fiber of the polynomial of degree $48$ has genus one
\cite[\S3]{Heitmann1990}. For $e=1$, this polynomial is $Q$, and its fibers are those of our
elliptic fibration.
We know of no treatment of the data $\mathfrak S(e)$ with $e\ge2$.
For $e\ge4$, the degrees have maximum $16e(3e+1)\ge832$, beyond the range of the results on
degrees above.

\subsection{Notation}\label{subsec:notation}

We use the notation of \cite[\S\OBnotation]{PaperI}. An object of the range is written with a
plain letter, and the corresponding object of the domain with the same letter and a tilde. A
letter that names a space, a curve, a point, a map or a coordinate is used on one side only. The
letter $D$ denotes the branch curve, its closure in $\PPr$ and its proper transforms.
\Cref{subsec:trees} defines the determinant, the branches and the twigs of a tree of curves.
\Cref{tab:notation,tab:conventions} list the objects, accents and letters, and
\cite[Table~\OBnames]{PaperI} Orevkov's names.

The proof also uses a rational elliptic surface $S_0$ with a fibration $t$, its blow-up $S_0'$
\textup{(}\cref{sec:blowup}\textup{)} and its plane model, a projective plane $\PP^2$ that contains
an affine plane $\mathbb A$. These spaces are neither the domain nor the range, and their letters
name no object of the domain or of the range. The surface $S_0$ is obtained from a compactification
$\tX''$ of the domain by the contraction of one curve $\check G$ to a point $s_0$
\textup{(}\cref{thm:elliptic}\textup{)}. A curve, a divisor or a point of $\tX''$, or of the surface
$\tX'$ before it, that is mapped onto a named object of $S_0$ has the letter of that object with a
check \textup{(}\cref{tab:check}\textup{)}.

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Domain & Range\\\midrule
affine and projective plane & $\Cd\subset\PPd$ & $\Cr\subset\PPr$\\
compactification & $\tX$, with $f\colon\tX\to X$; $\tX'$, $\tX''$ & $X$\\
normalization of $X$ in the function field of $\Cd$ & $\bar X$, with $\bar f\colon\bar X\to X$ & \\
minimal compactification & $\hX$, with $\hf\colon\hX\to X$ & \\
boundary & $\tL=\tX\setminus\Cd$, $\hL=\hX\setminus\Cd$ & $L=X\setminus\Cr$\\
distinguished curves & $\tL_1$, $\tL_2$, $\tD$ & $L_1$, $L_2$, $D$\\
a chain and determinants & $\tilde\gamma_Q$; $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$ & $\gQ$; $d_D$, $d_2$, $d_Q$\\
\bottomrule
\end{tabular}
\caption{The notation for the two sides. The objects are defined in \cref{sec:setting}, and
$\tX'$, $\tX''$ in the proof of \cref{prop:collapse}.}
\label{tab:notation}
\end{table}

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Example\\\midrule
bar & normalization, on the domain side & $\bar X$, $\bar f$\\
hat & minimal compactification, on the domain side & $\hX$, $\hL$\\
$d$ with an index & determinant of the chain or branch of that name & $d_R=\det\gR$, $\tilde d_Q=\det\tilde\gamma_Q$\\
prime & the other branch at a vertex & $d_2'$\\
index $1$, $2$ & the curve $L_1$, $L_2$, or $\tL_1$, $\tL_2$ & $\gtwo$, the twig of $L$ at $L_2$\\
$n$ & ramification index along a curve & $n_2$, along $\tL_2$\\
$\iota$ & ramification index at a point & $\iota_z$\\
$m$ & degree of the restriction of $f$ to a curve & $m_2$, on $\tL_2$\\
check & a curve or point of $\tX''$ over a named object of $S_0$ & \cref{tab:check}\\
\bottomrule
\end{tabular}
\caption{Accents and letters. The accents have no other meaning.}
\label{tab:conventions}
\end{table}

\begin{table}[H]
\small
\begin{tabular}{@{}ll@{}}
\toprule
On $\tX''$ & Image on $S_0$\\\midrule
$\check\Phi_\infty$ & the fiber $\Phi_\infty$ of $t$ over $\infty$\\
$\check\Theta_0$, $\check\Theta_i''$, $\check\Theta_i'$ & its components $\Theta_0$, $\Theta_i''$, $\Theta_i'$\\
$\check\Sigma_1$, $\check\Sigma_2$, $\check\Sigma_3$ & the sections $\Sigma_1$, $\Sigma_2$, $O$\\
$\check R_0$, $\check r_0$ & the critical curve $R_0$ and its point $r_0$ on $\Phi_\infty$\\
$\check G$ & the point $s_0$, and the curve $G$ of $S_0'$ \textup{(}\cref{sec:blowup}\textup{)}\\
\bottomrule
\end{tabular}
\caption{The curves of $\tX''$ with a check, and the objects of $S_0$ onto which they are mapped.}
\label{tab:check}
\end{table}

\subsection{Organization}

\Cref{sec:setting} recalls \cite{PaperI}.
\Cref{sec:boundary} contracts the boundary for the data $\mathfrak S(e)$, \cref{sec:elliptic}
constructs the elliptic surface, \cref{sec:plane} gives the plane model and the normal form, and
\cref{sec:parity} proves \cref{thm:main}. \Cref{sec:open} states open questions, and
\cref{sec:computations} describes the scripts and the Lean formalization.

\subsection{AI disclosure}

The proofs, the computations and the text were produced with Claude Fable~5.2 and Claude
Opus~5.5.
The author directed the research, chose the problems and the standards for publication, and
edited the manuscript. The author is responsible for the submission.
\section{Orevkov maps}\label{sec:setting}

This section recalls, without proofs, the definitions and results of \cite{PaperI} that this
paper uses. Throughout, $F=(P,Q)\colon\Cd\to\Cr$
is a non-injective Keller map, and $N$ is its topological degree.

\subsection{Conventions}\label{subsec:trees}

The boundaries in this paper are trees of rational curves, and we use the terms of
\cite[\S\OBtrees]{PaperI} for them. Let $\Gamma$ be a compact curve on a smooth surface whose
components are smooth rational curves, any two of which meet transversally in at most one point,
no three through one point, and whose dual graph is a tree. We identify components with vertices
of the dual graph. The \emph{determinant} $\det\Gamma$ of $\Gamma$ is the determinant of minus
the intersection matrix of its components, and the empty curve has determinant $1$
\cite[\S1.1]{Orevkov2001}. The curve $\Gamma$ is a \emph{linear chain} if its components can be
numbered $t_1,\dots,t_r$ so that $t_i$ meets $t_{i+1}$ for $i<r$. A \emph{branch} of $\Gamma$ at a
vertex $t$ is the closure of a connected component of $\Gamma\setminus t$
\cite[\S1.1]{Orevkov2001}. It meets $t$ in exactly one point, at which we say it is
\emph{attached}. The \emph{valency} of $t$ is the number of branches at $t$. A \emph{twig} at $t$
is a branch at $t$ that is a linear chain attached to $t$ at one of its ends.
If $t$ has valency at least $3$, the twigs at $t$ are the maximal twigs of $\Gamma$ that meet $t$,
in the sense of Fujita \cite[\S3]{Fujita1982}. We follow the definition as stated in
\cite[\S2.1]{Palka2019}.

\subsection{The compactification of the range}\label{subsec:range}

Recall that the \emph{branch curve} $D\subset\Cr$ of $F$ is the union of the images in the range of the
dicritical components of $F$ \cite[Definition~\OBbranch]{PaperI}.
It is the set of points over which $F$ is not proper \cite[Lemma~\OBnonproper]{PaperI}.
Suppose that $D$ has one place at infinity and two characteristic pairs there
\cite[Definition~\OBpairs]{PaperI}. Let $l$ be the line at infinity of $\PPr$, and $p_\infty$ the
point of the closure of $D$ on $l$. Choose affine coordinates
$(u',v')$ of the range such that the level curves of $v'$ pass through $p_\infty$ and those of
$u'$ do not, and let $r'<r''$ be the numbers of points in which $D$ meets a general level curve of
$v'$ and of $u'$. Then $(\xi_\infty,\eta_\infty)=(1/u',v'/u')$ are local coordinates of $\PPr$
at $p_\infty$, in which $l=\{\xi_\infty=0\}$. Let $X\to\PPr$ be the shortest composition of blow-ups at $p_\infty$ and at
points infinitely near to it after which the union of the proper transform of $D$ and of the
total transform $L$ of $l$ has normal crossings near $L$. We keep the notation $D$ and $l$
for the proper transforms in $X$.

\begin{proposition}[The boundary of $X$, {\cite[Proposition~\OBrange]{PaperI}}]\label{prop:range}
Let $D$ have two characteristic pairs at infinity. Then $X$ is obtained from $\PPr$ by two
toric modifications, compositions of blow-ups given by fans \textup{(}\cref{subsec:toric}\textup{)},
and the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:range:a} The first modification is centered at $p_\infty$. It gives a surface
$X_1$ and creates a component $L_1$ of $L$. On $X_1$, the total transform of $l$ consists of
$L_1$ and two linear chains attached to $L_1$ at one of their ends. One ends with $l$ and has
determinant $r'/\gcd(r',r'')$, the other ends with the exceptional curve $E_X$ of the first
blow-up at $p_\infty$ and has determinant $r''/\gcd(r',r'')$. The proper transform of $D$
passes through a point $p_Q$ of $L_1$ that lies on no other component of the boundary
$X_1\setminus\Cr$ of $X_1$.
\item\label{prop:range:b} The second modification is centered at $p_Q$. It creates a component
$L_2$, a linear chain $\gQ$ between $L_1$ and $L_2$, and a twig $\gtwo$ of $L$ at $L_2$, of
determinants $d_Q$ and $d_2=\gcd(r',r'')\ge2$, with $\gcd(d_2,d_Q)=1$. The branch
$\gQ\cup L_2\cup\gtwo$ of $L$ at $L_1$ contracts to the smooth point $p_Q$.
\item\label{prop:range:c} The curve $D$ meets $L$ in a single point $p$, which lies on $L_2$
and on no other component of $L$, and $D$ is transversal to $L_2$ there.
\end{enumerate}
In particular, the two chains of \ref{prop:range:a} are the twigs of $L$ at $L_1$, and $L_1$ is
the only component of $L$ that meets three other components of $L$.
\end{proposition}

We write $\gR$ and $\gD$ for the two twigs of $L$ at $L_1$ and $d_R$, $d_D$ for their
determinants. Either twig may be called $\gR$. For Orevkov maps, \cref{prop:shape} fixes
the choice. We write $p_R$, $p_D$, $p_Q$ for the points of $L_1$ where $\gR$, $\gD$, $\gQ$ are
attached, and $q_Q$, $q_2$ for the points of $L_2$ where $\gQ$ and $\gtwo$ are attached. By
\cref{prop:range}, $d_R$ and $d_D$ are the numbers $r'/d_2\ge1$ and
$r''/d_2\ge2$ in some order. Let $d_2'$ be the determinant of the branch of $L$ at $L_2$ that
contains $L_1$ \textup{(}\cref{fig:range}\textup{)}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=4pt}},
  sm/.style={font=\scriptsize},
]
\coordinate (L1) at (0,0);
\coordinate (L2) at (4.8,0);
\coordinate (ER) at (-2.2,1.9);
\coordinate (ED) at (-2.2,-1.9);
\coordinate (G2) at (7.8,0);
\coordinate (Db) at (4.8,-1.6);

\draw (L1) -- ($(L1)!0.3!(ER)$);
\draw[dashed] ($(L1)!0.3!(ER)$) -- (ER);
\draw (L1) -- ($(L1)!0.3!(ED)$);
\draw[dashed] ($(L1)!0.3!(ED)$) -- (ED);
\draw (L1) -- ($(L1)!0.2!(L2)$);
\draw[dashed] ($(L1)!0.2!(L2)$) -- ($(L1)!0.8!(L2)$);
\draw ($(L1)!0.8!(L2)$) -- (L2);
\draw (L2) -- ($(L2)!0.3!(G2)$);
\draw[dashed] ($(L2)!0.3!(G2)$) -- (G2);
\draw[->,>=stealth] (L2) -- (Db);

\node[v] at (L1) {};
\node at (0.2,-0.42) {$L_1$};
\node[v,label={[label distance=1pt]above:$L_2$}] at (L2) {};
\node[v] at (ER) {};
\node[v] at (ED) {};
\node[v] at (G2) {};
\node[below] at (Db) {$D$};

\draw[br] (ER) -- ($(L1)!0.4!(ER)$) node[midway,above right=5pt and 3pt] {$\gR$};
\draw[br] ($(L1)!0.4!(ED)$) -- (ED) node[midway,below right=5pt and 3pt] {$\gD$};
\draw[br] ($(L1)!0.25!(L2)$) -- ($(L1)!0.83!(L2)$)
  node[midway,above=8pt] {$\gQ$\quad($\det\gQ=d_Q$)};
\draw[br] ($(L2)!0.25!(G2)$) -- (G2) node[midway,above=8pt] {$\gtwo$};

\node[sm] at (-0.78,0.28) {$p_R$};
\node[sm] at (-0.25,0.62) {$d_R$};
\node[sm] at (-0.78,-0.28) {$p_D$};
\node[sm] at (-0.25,-0.62) {$d_D$};
\node[sm] at (0.8,-0.2) {$p_Q$};
\node[sm] at (0.8,0.2) {$1$};
\node[sm] at ($(L2)+(-0.5,-0.2)$) {$q_Q$};
\node[sm] at ($(L2)+(-0.5,0.2)$) {$d_2'$};
\node[sm] at ($(L2)+(0.5,-0.2)$) {$q_2$};
\node[sm] at ($(L2)+(0.5,0.2)$) {$d_2$};
\node[sm] at ($(L2)+(-0.2,-0.5)$) {$p$};
\end{tikzpicture}
\caption{The boundary $L$ of $X$ and the curve $D$. A vertex is a component of $L$, an edge
an intersection point, and a dashed segment a linear chain, named by the brace. The chain $\gQ$
may be empty. The arrow is $D$. At the ends of the edges at $L_1$ and $L_2$ are written the
point of attachment and the determinant of the branch in that direction.}
\label{fig:range}
\end{figure}

The following relations are \cite[(8), (9)]{Orevkov2001}.

\begin{lemma}[{\cite[Lemma~\OBrangerel]{PaperI}}]\label{lem:range-relations}
Let $D$ have two characteristic pairs at infinity. The determinants of the branches of $L$ at
$L_1$ and $L_2$ satisfy
\begin{gather*}
  \gcd(d_D,d_R)=\gcd(d_2,d_2')=1 , \tag{Or8}\label{eq:O8}\\
  -d_Q=d_2'-d_Rd_Dd_2 . \tag{Or9}\label{eq:O9}
\end{gather*}
\end{lemma}

Once the labeling $\gR$, $\gD$ is chosen, we take the coordinates $(u,v)$ of the range to be
$u'$ and $v'$ in the following order. The level curves of $u$ meet $D$ in $d_Dd_2$ points, and
those of $v$ in $d_Rd_2$ points \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:b}\textup{)}.
We always write $F=(P,Q)$ in these coordinates, that is, $P=u\circ F$ and $Q=v\circ F$. This is
the order of the coordinates in \cite[(16)]{Orevkov2001}. Passing from given affine coordinates of the range
to $(u,v)$ replaces $F$ by its composition with an affine automorphism of the range. This changes
neither the assumptions nor the conclusions of this paper, except that the statements about $P$
and $Q$ refer to these coordinates. If $d_D>d_R$, then $u=u'$ and $v=v'$. Otherwise, $u=v'$ and $v=u'$.

The function $v'$ is a morphism from $X$ to $\PP^1$. Its level curves form the pencil of
the lines through $p_\infty$, whose only base point is $p_\infty$. The first blow-up of $X\to\PPr$
is the blow-up of $p_\infty$ \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:a}\textup{)},
and on the blow-up of $\PPr$ at $p_\infty$ this pencil has no base point.

\subsection{Toric modifications}\label{subsec:toric}

We write $(i,j)\wedge(i',j')=ij'-ji'$ as in \cite[\S1.4]{Orevkov2001}. A unimodular fan in the
cone spanned by $(1,0)$ and $(0,1)$ defines a toric modification with respect to local
coordinates $(\xi_y,\eta_y)$ at a point $y$ of a smooth surface. The divisor of a ray $(i,j)$ is
the curve along which $\xi_y$ and $\eta_y$ vanish to the orders $i$ and $j$
\cite[\S3.3]{Fulton1993}.

\begin{lemma}[A toric step, {\cite[Lemma~\OBtoricstep]{PaperI}}]\label{lem:toric-step}
Let $(\xi_y,\eta_y)$ be local coordinates at a point $y$ of a smooth surface, and let
$\mathcal C$ be an irreducible germ of a curve at $y$ with a parametrization
\[
  \xi_y=\tau^{e},\qquad \eta_y=\sum_{i\ge h}c_i\tau^i,\qquad c_h\ne0 ,
\]
where $\tau$ is a local parameter of $\mathcal C$, $e\ge2$ and $e\nmid h$. Let
$\delta=\gcd(e,h)$ and $\mathbf w=(w_1,w_2)=(e/\delta,h/\delta)$. Then $w_1\ge2$. Starting from
the cone spanned by $(1,0)$ and $(0,1)$, subdivide repeatedly the cone that contains $\mathbf w$
in its interior by the sum of its two generators, until $\mathbf w$ is a ray. Let $\pi$ be the
corresponding toric modification with respect to $(\xi_y,\eta_y)$. It is a composition of
blow-ups at points over $y$. The divisors of $(1,0)$ and $(0,1)$ are the proper transforms of
$\{\xi_y=0\}$ and $\{\eta_y=0\}$, and the others are the exceptional curves of $\pi$. Let $E$ be
the divisor of $\mathbf w$. The proper transform $\mathcal C'$ of $\mathcal C$ meets the total
transform of $\{\xi_y=0\}$ in a single point $y'$. This point lies on $E$ and on no other divisor
of a ray, and $(\mathcal C'\cdot E)_{y'}=\delta$.
\end{lemma}

Toric surfaces with respect to a sublattice of $\Z^2$ are used in \cref{lem:toric}. Let
$\Xi\subset\Z^2$ be a sublattice of index $N'$. For $\mathbf u,\mathbf w\in\Xi$, we write
$\mathbf u\wedge_\Xi\mathbf w=(\mathbf u\wedge\mathbf w)/N'$, the exterior product with respect to
a basis of $\Xi$. It is an integer. A sequence of vectors of $\Xi$ that are primitive in $\Xi$ is
a fan that is \emph{unimodular with respect to $\Xi$} if $\mathbf r\wedge_\Xi\mathbf r'=1$ for any
two consecutive vectors $\mathbf r$, $\mathbf r'$. Its toric surface with respect to $\Xi$ is
smooth, and the divisors of consecutive rays meet transversally in one point.

\begin{definition}[{\cite[Definition~\OBminsub]{PaperI}}]\label{def:minimal-subdivision}
Let $\mathbf u,\mathbf w\in\Xi$ be primitive in $\Xi$ with $\mathbf u\wedge\mathbf w>0$. A
\emph{unimodular subdivision} of the cone spanned by $\mathbf u$ and $\mathbf w$ is a fan
$\mathbf u=\mathbf r_0,\mathbf r_1,\dots,\mathbf r_{k+1}=\mathbf w$, unimodular with respect to $\Xi$,
whose vectors lie in the cone. Then $\mathbf r_i\wedge\mathbf r_j>0$ for $i<j$. The rays
$\mathbf r_1,\dots,\mathbf r_k$ are its \emph{inner rays}, and for an inner ray $\mathbf r_i$ we
put $b_i=\mathbf r_{i-1}\wedge_\Xi\mathbf r_{i+1}$. The subdivision is \emph{minimal} if $b_i\ge2$
for every inner ray.
\end{definition}

\begin{lemma}[{\cite[Lemma~\OBfans]{PaperI}}]\label{lem:fans}
Let $\Xi\subset\Z^2$ be a sublattice, and let $\mathbf u,\mathbf w\in\Xi$ be primitive in $\Xi$
with $\mathbf u\wedge\mathbf w>0$.
\begin{enumerate}[label=\textup{(Fn\arabic*)}, ref=\textup{(Fn\arabic*)}]
\item\label{lem:fans:T1} The cone spanned by $\mathbf u$ and $\mathbf w$ has exactly one minimal
unimodular subdivision \textup{(}\cref{def:minimal-subdivision}\textup{)}. Every unimodular
subdivision of the cone is obtained from it by repeatedly adding the sum of two consecutive rays. On the toric surface, this operation is the blow-up of the
intersection point of the divisors of the two rays. Consequently, if a unimodular fan $\mathcal F'$
refines a unimodular fan $\mathcal F$, then the toric surface of $\mathcal F$ is obtained from that
of $\mathcal F'$ by successively contracting $(-1)$-curves, which are divisors of rays that do not
belong to $\mathcal F$.
\item\label{lem:fans:T3} In a unimodular fan, let $\mathbf r_-$, $\mathbf r$, $\mathbf r_+$ be
consecutive rays. Then $\mathbf r_-+\mathbf r_+=b\,\mathbf r$ with
$b=\mathbf r_-\wedge_\Xi\mathbf r_+$, and the divisor of $\mathbf r$ has self-intersection $-b$.
This holds also if the divisors of $\mathbf r_-$ and $\mathbf r_+$ are not compact.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma~\OBfirststage]{PaperI}}]\label{lem:first-stage}
Let $D$ have two characteristic pairs at infinity. The resolution of $D$ at infinity
\textup{(}\cref{subsec:range}\textup{)} consists of two toric modifications.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:first-stage:a} The first modification is toric with respect to $(\xi_\infty,\eta_\infty)$,
that is, it is a subdivision of the cone spanned by $(1,0)$ and $(0,1)$. It creates the vertex $L_1$ of
$L$, with primitive ray $(r'',r''-r')/\gcd(r',r'')$. The branch of $L$ at $L_1$ on the side of
$(0,1)$ ends with the exceptional curve $E_X$ of the first blow-up at $p_\infty$
\textup{(}ray $(1,1)$\textup{)}, and the branch on the side of $(1,0)$ ends with $l$. Both are
twigs of $L$ at $L_1$.
\item\label{lem:first-stage:b} We have $\{r',r''\}=\{d_Rd_2,d_Dd_2\}$, where $d_R$ and $d_D$ denote the
determinants of the two twigs and $d_2=\gcd(r',r'')$ is the determinant of the twig $\gtwo$ of $L$
at $L_2$ \textup{(}\cref{lem:second-stage}\ref{lem:second-stage:b}\textup{)}.
\item\label{lem:first-stage:c} For every $c\in\C$, the closure of the line $\{v'=c\}$ meets $L$
in a single point. It is a point of $E_X$ that lies on no other component of $L$, and the
intersection is transversal. The closures of the lines $\{u'=c\}$ all pass through the point
$q_\infty$ of $l$ on the closure of $\{u'=0\}$, transversally to $l$ and with pairwise distinct
tangents, and meet $L$ in no other point. The point $q_\infty\ne p_\infty$ lies on no other
component of $L$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma~\OBsecondstage]{PaperI}}]\label{lem:second-stage}
Let $D$ have two characteristic pairs at infinity, let $h_2$ be as in \cite[Definition~\OBpairs]{PaperI}, and let $p_Q$ be the point of $L_1$ through which the proper
transform of $D$ passes on $X_1$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:second-stage:a} There are local coordinates $(\xi_Q,\eta_Q)$ at $p_Q$ with
$L_1=\{\xi_Q=0\}$ in which the proper transform of $D$ has a parametrization
\[
  \xi_Q=\tau^{\gcd(r',r'')},\qquad \eta_Q=\sum_{i\ge q}c_i'\tau^i,\qquad c_q'\ne0,\qquad
  q=h_2-(r''-r'),
\]
and $\gcd(r',r'',q)=1$.
\item\label{lem:second-stage:b} The surface $X$ is obtained from the surface of the first modification by
the toric modification of \cref{lem:toric-step} with respect to $(\xi_Q,\eta_Q)$, for the ray
$(\gcd(r',r''),q)$. This is the second modification. It creates the divisor $L_2$ of this ray, the linear
chain $\gQ$ between $L_1$ and $L_2$, and the linear chain $\gtwo$ between $L_2$ and the proper
transform of $\{\eta_Q=0\}$, which is a twig of $L$ at $L_2$. Their determinants are $d_Q=q$ and
$d_2=\gcd(r',r'')\ge2$.
\end{enumerate}
\end{lemma}

The letters $e$, $h$, $w_1$, $w_2$, $y$ and $E$ in \cref{lem:toric-step}, $k$, $b$ and $b_i$ in
\cref{def:minimal-subdivision,lem:fans}, and $h_2$ and $q$ in \cref{lem:second-stage} are local to these
statements. Elsewhere, they have the meanings given in the later sections.

\subsection{Compactifications of the domain}\label{subsec:domain}

On the side of the domain, we use the compactifications of \cite{PaperI}.

\begin{definition}[{\cite[Definition~\OBcompactification]{PaperI}}]\label{def:compactification}
A \emph{compactification of $F$} is a triple $(\tX,X,f)$, where $\tX$ is a smooth projective
surface that contains the domain $\Cd$ as an open subset and $f\colon\tX\to X$ is a morphism
that extends $F$. Its \emph{boundary} $\tL=\tX\setminus\Cd$ must be a curve with simple normal
crossings.
\end{definition}

We write $\tL_\infty=f^{-1}(L)$, and $\tL_{FC}$ for the closure of $\tL\setminus\tL_\infty$. Let $\bar X$ be the
normalization of $X$ in the function field of the domain and $\bar f\colon\bar X\to X$ the induced
finite morphism, of degree $N$.
The domain $\Cd$ is an open subset of $\bar X$, and $\bar f$ is branched only over $L\cup D$,
because $F$ is \'etale and the curves of $\bar X\setminus\Cd$ lie over $L$ or over $D$.

\begin{definition}[{\cite[Definition~\OBnormalized]{PaperI}}]\label{def:normalized}
Let $\hX\to\bar X$ be the minimal resolution of the singularities of $\bar X$
\cite[Chapter~III, (6.2)]{BHPV}, and $\hf\colon\hX\to X$ its composition with $\bar f$. The
\emph{minimal compactification} of $F$ is the triple $(\hX,X,\hf)$.
\end{definition}

We write $\hL=\hX\setminus\Cd$ and $\hL_\infty=\hf^{-1}(L)$. A component $E$ of $L$ is
\emph{unsplit} under $F$ if exactly one curve of $\bar X$ lies over $E$.

\begin{definition}[Orevkov maps, {\cite[Definition~\OBclass]{PaperI}}]\label{ass:class}
A non-injective Keller map $F$ is an \emph{Orevkov map} if the following conditions hold:
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{ass:class:D} its branch curve $D$ has one place at infinity and two characteristic
pairs there, so that $X$, $L$ and the notation of \cref{subsec:range} are defined;
\item\label{ass:class:dic} $F$ has exactly one dicritical component, that is, exactly one of
the curves of $\bar X\setminus\Cd$ does not lie over $L$;
\item\label{ass:class:L1} $L_1$ is unsplit under $F$.
\end{enumerate}
\end{definition}

\begin{definition}[The shape of Orevkov's figures, {\cite[Definition~\OBshape]{PaperI}}]\label{def:shape}
For a compactification $(\tX,X,f)$ of $F$, we consider the following properties.
\begin{enumerate}[label=\textup{(Sh\arabic*)}, ref=\textup{(Sh\arabic*)}]
\item\label{ass:F1} \emph{The dicritical component.} The only component of $\tL_{FC}$ on which
$f$ is not constant is $\tD$. The map $f$ ramifies along $\tD$ with index $n$, and
$f|_{\tD}\colon\tD\to D$ has degree $m$. The curve $\tL_{FC}$ is a linear chain with end
$\tD$. The rest $H$ of it \textup{(}of determinant $d_H$, possibly empty\textup{)} is mapped to a
single point of $\Cr$. The curve $\tD$ meets $\tL_\infty$ in one point.
\item\label{ass:F2} \emph{Over $L_1$.} The only component of $\tL$ mapped onto $L_1$ is $\tL_1$.
The map $f$ ramifies along $\tL_1$ with index $n_1$, and $f|_{\tL_1}$ has degree $m_1$. Hence
$N=m_1n_1$.
\item\label{ass:F3} \emph{The points of $\tL_1$.} The points of $\tL_1$ over $p_R$, $p_D$, $p_Q$
and the ramification indices of $f|_{\tL_1}$ at them are the following. Over $p_R$, there are
$k_R$ points, all of index $d_R$. Over $p_D$, there are one point of index $\iota_D$ and $k_D$ points
of index $d_D$. Over $p_Q$, there are one point of index $\iota_Q$ and $k_Q$ points of index $1$.
\item\label{ass:F4} \emph{The branches at $\tL_1$.} At each point of \ref{ass:F3}, exactly one
branch of $\tL$ at $\tL_1$ is attached, and there are no other branches. The branches at the
points over $p_R$ and $p_D$ are linear chains, of determinant $\tilde d_D$ for the point of index
$\iota_D$ and of determinant $1$ for the others. The $k_Q$ branches at the points of index $1$
over $p_Q$ are linear chains of determinant $1$. The branch at the point of index $\iota_Q$, the
\emph{dicritical branch}, contains $\tL_2$ and $\tD$.
\item\label{ass:F5} \emph{Over $L_2$.} The only component of the dicritical branch mapped onto $L_2$
is $\tL_2$. The map $f$ ramifies along $\tL_2$ with index $n_2$, and $f|_{\tL_2}$ has degree
$m_2$. The part $\tilde\gamma_Q$ of $\tL$ between $\tL_1$ and $\tL_2$ is a linear chain of
determinant $\tilde d_Q$. The restriction $f|_{\tL_2}$ has ramification index $m_2$ at the point where
$\tL_2$ meets this chain, and this point is the only point of $\tL_2$ over $q_Q$.
\item\label{ass:F6} \emph{The branches at $\tL_2$.} The points of $\tL_2$ over $q_2$ are one
point of index $\iota_2$ and $k_2$ points of index $d_2$. The branches attached at them are linear
chains, of determinants $\tilde d_2$ and $1$ respectively. Among the points of $\tL_2$ over $p$,
exactly one \textup{(}of index $\iota_\Lambda$\textup{)} carries a branch, and this branch contains
$\tD$. The branches of $\tL$ at $\tL_2$ are these and the branch containing $\tL_1$.
\end{enumerate}
\begin{enumerate}[label=\textup{(Sh7$'$)}, ref=\textup{(Sh7$'$)}]
\item\label{ass:F7prime} \emph{The shape of the tree.} The part $\Lambda$ of $\tL$ between
$\tL_2$ and $\tD$ is a linear chain \textup{(}possibly empty\textup{)}, and the only vertices of
$\tL$ of valency at least $3$ are $\tL_1$ and $\tL_2$.
\end{enumerate}
\end{definition}

\begin{lemma}[{\cite[Lemma~\OBtoric]{PaperI}}]\label{lem:toric}
Let $\mathcal F=(\mathbf v_0,\dots,\mathbf v_{r+1})$, $r\ge0$, be a fan that is unimodular with respect to $\Z^2$
\textup{(}\cref{subsec:toric}\textup{)}, $X_{\mathcal F}$
its toric surface and $E_0,\dots,E_{r+1}$ the divisors of its rays. The curves $E_1,\dots,E_r$ form a compact
linear chain of determinant $\mathbf v_0\wedge\mathbf v_{r+1}$
\cite[Proposition~1.5]{Orevkov2001}. Let $V$ be a neighborhood of $E_1\cup\dots\cup E_r$ and of
the points $E_0\cap E_1$, $E_r\cap E_{r+1}$ \textup{(}of the point $E_0\cap E_1$ if
$r=0$\textup{)} that is invariant under the action of the compact torus and meets $E_0$ and
$E_{r+1}$ in connected sets. Suppose that the
inclusion of $V^\circ=V\setminus(E_0\cup\dots\cup E_{r+1})$ into the torus $(\C^*)^2$ induces an
isomorphism of fundamental groups. Let $W$ be a connected normal surface and
$\varphi\colon W\to V$ a finite morphism of degree $N'$, unramified outside
$E_0\cup\dots\cup E_{r+1}$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:toric:a} $W$ is an open subset of the toric surface of the same cones with
respect to a sublattice $\Xi\subset\Z^2$ of index $N'$. Over each $E_i$, there is exactly one
curve $\tilde E_i$ of $W$. The ramification index $n_{\tilde E_i}$ of $\varphi$ along $\tilde E_i$ is
the positive integer for which $n_{\tilde E_i}\mathbf v_i$ generates $\langle\mathbf v_i\rangle\cap\Xi$,
and $\tilde E_i\to E_i$ has degree $N'/n_{\tilde E_i}$.
\item\label{lem:toric:d} The singular points of $W$ lie over the points $E_i\cap E_{i+1}$. The
minimal resolution of the singularities of $W$ is an open subset of the toric surface, with
respect to $\Xi$, of the fan obtained by subdividing each cone of $\mathcal F$ minimally with
respect to $\Xi$. In it, the proper transforms of $\tilde E_0,\dots,\tilde E_{r+1}$ are smooth, the
part between $\tilde E_0$ and $\tilde E_{r+1}$ is a linear chain, and the union of $\tilde E_0$,
of this chain and of $\tilde E_{r+1}$ has simple normal crossings.
\end{enumerate}
\end{lemma}

\begin{definition}[The toric neighborhoods, {\cite[Definition~\OBneighborhoods]{PaperI}}]\label{def:neighborhoods}
Let $\gamma$ be one of the linear chains $\gR$, $\gD$, $\gQ$, $\gtwo$ and $B=\gQ\cup L_2\cup\gtwo$ of
$L$, and $r\ge0$ the number of its components. Let $E_0$ be the curve to which $\gamma$ is attached, that is, $L_2$ for $\gtwo$ and $L_1$ for the
others. Let $E_{r+1}$ be the curve that meets the other end of $\gamma$. It is $L_2$ for $\gQ$. For the
other chains, it is not a component of $L$. It is the proper transform of the line $\{u'=0\}$ or
$\{v'=0\}$ for $\gR$ and $\gD$, and that of the curve $\{\eta_Q=0\}$ of \cref{lem:second-stage}
for $\gtwo$ and $B$. The curve $E_0$, the components of $\gamma$ and $E_{r+1}$ are the divisors of
consecutive rays $\mathbf v_0,\dots,\mathbf v_{r+1}$ of a fan of one of the two toric
modifications of \cref{prop:range}. We write $V_\gamma$ for a neighborhood as in \cref{lem:toric} for
this fan, and $V_R$, $V_D$, $V_Q$, $V_2$ for $V_{\gR}$, $V_{\gD}$, $V_{\gQ}$, $V_{\gtwo}$. We
take $V_R$, $V_D$, $V_Q$ and $V_2$ disjoint from $D$. Finally, $V_p$ is a
neighborhood of $p$ as in \cref{lem:toric} with $r=0$, $E_0=L_2$ and $E_1=D$, for local
coordinates at $p$ whose axes are $L_2$ and $D$.
\end{definition}

As $\bar f$ is branched only over $L\cup D$, \cref{lem:toric} applies to every connected component of
$\bar f^{-1}(V)$ for $V=V_R,V_D,V_Q,V_2,V_p$. The curve $D$ meets $V_B$ but is not one of its
toric divisors, so over $V_B$ the lemma applies only to the connected components of
$\bar f^{-1}(V_B)$ that contain no curve along which $\bar f$ ramifies over $D$.

For a point $z$ of $\tL_1$ or of $\tL_2$, we write $\iota_z$ for the ramification index at $z$ of
the restriction of $\hf$ to $\tL_1$ or to $\tL_2$.

\begin{lemma}[{\cite[Lemma~\OBcanonical]{PaperI}}]\label{lem:canonical}
Let $F$ be an Orevkov map, with minimal compactification $(\hX,X,\hf)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:canonical:a}\label{lem:canonical:H} The chain $H$ of \ref{ass:F1} is the fiber of $\hX\to\bar X$ over a point of
$\bar X$ that does not lie over $L$. Every compactification of $F$ that satisfies \ref{ass:F1}
has a chain $H$ of the same determinant $d_H$.
\item\label{lem:canonical:b}\label{lem:canonical:leaves} \emph{The twigs.} The branches of $\hL$
at $\tL_1$ are attached at the points of $\tL_1$ over $p_R$, $p_D$ and $p_Q$, exactly one at each
of these points. Let $z$ be a point of $\tL_1$ over $p_R$. It lies over exactly one connected
component $W$ of $\bar f^{-1}(V_R)$, and $W\to V_R$ has degree $n_1\iota_z$. The branch of $\hL$
at $z$ consists of the curves of $\hX$ over the components of $\gR$ in $W$ and of the exceptional
curves of $\hX\to\bar X$ over the singular points of $W$. It is a non-empty linear chain of
determinant $d_R/\iota_z$, attached to $\tL_1$ at one of its ends. The same holds for $p_D$,
$V_D$, $\gD$ and $d_D$.
\item\label{lem:canonical:copies} \emph{The copies of $B$.} Exactly one point $z_Q$ of $\tL_1$
over $p_Q$ carries a branch that contains $\tD$, the dicritical branch. Let $\iota_Q=\iota_{z_Q}$.
Let $z\ne z_Q$ be a point of $\tL_1$ over $p_Q$, and $W$ the connected component of
$\bar f^{-1}(V_B)$ over which it lies. Then $\iota_z=1$, and $W\to V_B$ has degree $n_1$. The
branch of $\hL$ at $z$ consists of the curves of $\hX$ over the components of $B$ in $W$ and of
the exceptional curves of $\hX\to\bar X$ over the singular points of $W$. It is a linear chain of
determinant $1$, attached to $\tL_1$ at one of its ends. There are $m_1-\iota_Q$ such points $z$. If
$n_1=1$, then $\bar f$ maps $W$ isomorphically onto $V_B$.
\item\label{lem:canonical:c}\label{lem:canonical:main} \emph{Over $L_2$.} Let $W_Q$ be the
connected component of $\bar f^{-1}(V_Q)$ over which $z_Q$ lies. It has degree $n_1\iota_Q=n_2m_2$
over $V_Q$. Exactly one component $\tL_2$ of the dicritical branch is mapped onto $L_2$, and $W_Q$
contains the germ of $\tL_2$ at its only point over $q_Q$. The part $\tilde\gamma_Q$ of $\hL$
between $\tL_1$ and $\tL_2$ is a linear chain. It consists of the curves of $\hX$ over the
components of $\gQ$ in $W_Q$ and of the exceptional curves over the singular points of $W_Q$.
\item\label{lem:canonical:d} \emph{The branches at $\tL_2$.} The branches of $\hL$ at $\tL_2$ are
the following three kinds. The first is the branch that contains $\tL_1$. Next, there is
one branch at each point $z$ of $\tL_2$ over $q_2$, as in \ref{lem:canonical:leaves} with $V_2$,
$\gtwo$, $n_2$ and $d_2$ in place of $V_R$, $\gR$, $n_1$ and $d_R$. Last, there is one branch
$\Lambda\cup\tD\cup H$, attached at a point of $\tL_2$ over $p$, where $\Lambda$ is a
linear chain \textup{(}possibly empty\textup{)} that joins $\tL_2$ to $\tD$.
\item\label{lem:canonical:p} \emph{Over $p$.} Let $W_p$ be the connected component of
$\bar f^{-1}(V_p)$ that contains the point of $\tD$ over $p$. It contains a germ of $\tL_2$ and
the germ of $\tD$, and $\Lambda$ is the fiber of $\hX\to\bar X$ over the point of $W_p$ over $p$.
Hence $\hf(\Lambda)=\{p\}$, and if $\Lambda$ is empty, no curve contracted by $\hf$ passes
through the point $\tL_2\cap\tD$. At the other points $z$ of $\tL_2$ over $p$, the surface
$\bar X$ is smooth, $\iota_z=1$, and no branch of $\hL$ is attached.
\end{enumerate}
\end{lemma}

\begin{proposition}[The shape of the boundary, {\cite[Proposition~\OBshapeprop]{PaperI}}]\label{prop:shape}
Let $F$ be an Orevkov map. Then the boundary $\hL$ of the minimal compactification
$(\hX,X,\hf)$ has simple normal crossings, so that $(\hX,X,\hf)$ is a compactification of $F$.
It satisfies \ref{ass:F1} and \ref{ass:F2}. For a suitable labeling $\gR$, $\gD$ of the two twigs
of $L$ at $L_1$, it satisfies \ref{ass:F3}--\ref{ass:F6} and
\ref{ass:F7prime}.
\end{proposition}

\begin{definition}[{\cite[Definition~\OBdata]{PaperI}}]\label{def:data}
The \emph{numerical data} of an Orevkov map are the topological degree $N$ and the following
integers, attached to the minimal compactification $(\hX,X,\hf)$.
\begin{itemize}
\item $n$, $m$, $d_H$ in \ref{ass:F1}; $n_1$, $m_1$ in \ref{ass:F2}; $k_R$, $\iota_D$, $k_D$, $\iota_Q$,
$k_Q$ in \ref{ass:F3}; $n_2$, $m_2$ in \ref{ass:F5}; $\iota_2$, $k_2$, $\iota_\Lambda$ in \ref{ass:F6}.
\item The determinants $d_R$, $d_D$, $d_2'$, $d_2$, $d_Q$ of $\gR$, of $\gD$, of the branch of
$L$ at $L_2$ containing $L_1$, of $\gtwo$, and of $\gQ$ (\cref{subsec:range}).
\item The determinants $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$ in \ref{ass:F4}, \ref{ass:F6}, \ref{ass:F5}.
\item The determinant $\tilde d_1'$ of the branch of $\hL_\infty$ at $\tL_1$ that contains $\tL_2$,
and the determinant $d_\Lambda$ of the chain $\Lambda$ between $\tL_2$ and $\tD$, both in
\ref{ass:F7prime}.
\item $d_\infty=\det\hL_\infty$.
\end{itemize}
\end{definition}

\begin{proposition}[{\cite[Proposition~\OBrelations]{PaperI}}]\label{prop:relations}
Let $F$ be an Orevkov map.
The numerical data satisfy the relations
\cite[(8)--(15)]{Orevkov2001}, that is, \eqref{eq:O8} and \eqref{eq:O9} of
\cref{subsec:range}, and
\begin{gather}
  d_\infty\tilde d_Q=\tilde d_1'-d_\Lambda\tilde d_D\tilde d_2 , \tag{Or10}\label{eq:O10}\\
  d_D=\iota_D\tilde d_D,\quad d_2=\iota_2\tilde d_2,\quad
  \frac{\tilde d_Q}{d_Q}=\frac{n_1}{m_2}=\frac{n_2}{\iota_Q},\quad
  d_\Lambda=\frac{n_2}{m}=\frac{n}{\iota_\Lambda} , \tag{Or11}\label{eq:O11}\\
  k_Rd_R=\iota_D+k_Dd_D=\iota_Q+k_Q=m_1,\qquad \iota_2+k_2d_2=m_2 , \tag{Or12}\label{eq:O12}\\
  \iota_Q=k_R+k_D;\qquad \iota_\Lambda=k_2+1 , \tag{Or13}\label{eq:O13}\\
  \frac{\tilde d_D\tilde d_1'}{-d_\infty}=\frac{n_1}{m_1}\cdot\frac{d_Rd_D}{1},\qquad
  \frac{\tilde d_2\tilde d_Qd_\Lambda}{\tilde d_1'}=\frac{n_2}{m_2}\cdot\frac{d_Qd_2}{1} , \tag{Or14}\label{eq:O14}\\
  -d_\infty=d_H+n . \tag{Or15}\label{eq:O15}
\end{gather}
\end{proposition}

\section{The boundary for the data $\mathfrak S(e)$ and its contraction}\label{sec:boundary}

This section describes the boundary of the minimal compactification for the data
$\mathfrak S(e)$ defined below. It contracts this boundary to a surface that satisfies the
conditions $(\mathrm A_e)$ on its boundary curves \textup{(}\cref{def:N}\textup{)}.

\subsection{The data}

The main result concerns the following series of values of the numerical data.

\begin{definition}\label{def:series}
Let $e$ be a positive integer that is not divisible by $3$. The \emph{data $\mathfrak S(e)$} are
the following values of the numerical data of \cref{def:data}:
\begin{gather*}
  N=9e,\quad n=2,\quad m=1,\quad d_H=1,\quad d_\infty=-3,\quad n_1=n_2=1,\\
  m_1=9e,\quad d_R=3,\quad d_D=4e,\quad \iota_D=e,\quad \tilde d_D=4,\quad k_R=3e,\quad k_D=2,\\
  \iota_Q=3e+2,\quad k_Q=6e-2,\quad m_2=3e+2,\quad d_2=\tilde d_2=3e+1,\\
  \iota_2=1,\quad k_2=1,\quad \iota_\Lambda=2,\quad d_Q=(4e+1)(3e+2),\quad \tilde d_Q=4e+1,\\
  d_2'=24e^2+e-2,\quad \tilde d_1'=d_\Lambda=1 .
\end{gather*}
\end{definition}

These numbers satisfy the relations of \cref{prop:relations}. The condition $3\nmid e$ is the
condition $\gcd(d_R,d_D)=1$ of \eqref{eq:O8}.

\subsection{The range}\label{sec:series-range}

In the rest of this section, let $e$ be a positive integer not divisible by $3$, and let $F$ be an Orevkov map with the data $\mathfrak S(e)$. As $\tilde d_D=4\ge2$, the labeling of the
twigs is determined by $F$ \cite[Remark~\OBnaming]{PaperI}. As $d_D=4e>d_R=3$, the coordinates of the
range are $u=u'$ and $v=v'$ \textup{(}\cref{subsec:range}\textup{)}. So the
coordinates $(\xi_\infty,\eta_\infty)$ at $p_\infty$ are $(1/u,\,v/u)$. We use them and the local coordinates
$(\xi_Q,\eta_Q)$ at $p_Q$ of \cref{lem:second-stage}, with $L_1=\{\xi_Q=0\}$.
With respect to either pair, divisors of rays are defined as in \cref{subsec:toric}, on any
surface over $X$.

We use the following vectors of $\Z^2$: the ray $\mathbf c=(-1,-1)$ of the line $\{u=0\}$ with
respect to $(\xi_\infty,\eta_\infty)$, the vectors $\mathbf a=(1,4e+2)$ and $\mathbf b=(0,1)$, and
\begin{gather*}
  \mathbf w_k=(3k+1)\mathbf a+k\mathbf b\quad(0\le k\le e),\\
  \mathbf u_3=3\mathbf a+\mathbf b,\qquad \mathbf u_2=2\mathbf a+\mathbf b,\qquad
  \mathbf u_1=\mathbf a+\mathbf b ,
\end{gather*}
so that $\mathbf w_0=\mathbf a$.

\begin{lemma}\label{lem:range}
Let $e$ be a positive integer not divisible by $3$, and let $F$ be an Orevkov map with the data $\mathfrak S(e)$, with the coordinates and the vectors of \cref{sec:series-range}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:range:first} The ray of $L_1$ in the fan of $X_1$ is $\mathbf w=(4e,4e-3)$. The
components of $\gR$ are the divisors of the rays strictly between $\mathbf c$ and $\mathbf w$, and
those of $\gD$ are the divisors of the rays strictly between $\mathbf w$ and $(0,1)$. The last of
these is $E_X$, the divisor of $(1,1)$. Along the divisor of a ray $(i,j)$ with respect to
$(\xi_\infty,\eta_\infty)$, $u$ has a pole of order $i$ and $v$ a pole of order $i-j$.
\item\label{lem:range:poles} Near $p_Q$, the functions $u\,\xi_Q^{4e}$ and $v\,\xi_Q^{3}$ have
neither zeros nor poles. So, along the divisor of a ray $(i,j)$ with respect to $(\xi_Q,\eta_Q)$,
$u$ has a pole of order $4e\,i$ and $v$ a pole of order $3i$.
\item\label{lem:range:second} The rays of the second modification, with respect to $(\xi_Q,\eta_Q)$,
are, in their order,
\[
  (1,j)\ \ (0\le j\le 4e+1);\quad \mathbf w_k\ \ (0\le k\le e);\quad
  \mathbf u_3;\quad \mathbf u_2;\quad \mathbf u_1;\quad \mathbf b .
\]
The first is the ray of $L_1$, the ray $\mathbf w_e=(d_2,d_Q)$ is that of $L_2$, the rays between
them are those of $\gQ$, and $\mathbf u_3,\mathbf u_2,\mathbf u_1$ are those of $\gtwo$. The
divisor of $\mathbf b$ is not a component of $L$. In $X$, we have $L_2^2=-1$, and the divisors of
$\mathbf u_3$, $\mathbf u_2$, $\mathbf u_1$ have self-intersections $-(e+1)$, $-2$, $-2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof of \ref{lem:range:second} shows that the list is a unimodular fan in
which the divisor of every inner ray other than $(d_2,d_Q)$ has self-intersection at most $-2$,
and that the second modification produces the only such fan.

\ref{lem:range:first} By \cref{lem:first-stage}\ref{lem:first-stage:a},
\ref{lem:first-stage:b}, the ray of $L_1$ is $(r'',r''-r')/d_2$, where $r'<r''$ and
$\{r',r''\}=\{d_Rd_2,d_Dd_2\}$. As $d_R<d_D$, this gives $\mathbf w=(d_D,d_D-d_R)$. By
\cref{prop:range}\ref{prop:range:a}, the twig that ends with $l$ has determinant $r'/d_2=d_R$, so it is $\gR$. Its components
lie on the side of $(1,0)$.
By the proof of \cite[Lemma~\OBfirststage]{PaperI}, their rays lie strictly
between $\mathbf c$ and $\mathbf w$. The other twig is $\gD$, and it
ends with $E_X$. The orders follow from $u=1/\xi_\infty$ and $v=\eta_\infty/\xi_\infty$.

\ref{lem:range:poles} The closures of the level curves of $u$ and of $v$ meet $L$ only in points
of $l$ and of $E_X$ \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:c}\textup{)}, so they do
not pass through $p_Q$.
The point $p_Q$ lies on no component of the boundary of $X_1$
other than $L_1$ \textup{(}\cref{prop:range}\ref{prop:range:a}\textup{)}. So, near $p_Q$, the
only pole of $u$ and of $v$ is along $L_1$, of the orders $4e$ and $3$ by
\ref{lem:range:first}, and neither function has a zero there.

\ref{lem:range:second} We have $\mathbf w_e=(3e+1,(3e+1)(4e+2)+e)=(d_2,d_Q)$, because
$(4e+1)(3e+2)=(3e+1)(4e+2)+e$. The exterior products of consecutive rays of the list are
$1$. For the rays $(1,j)$ and $\mathbf a=(1,4e+2)$, this is $(1,j)\wedge(1,j+1)=1$. For the others,
it follows from $\mathbf a\wedge\mathbf b=1$, from $\mathbf w_e\wedge\mathbf u_3=1$, and from
\[
  \mathbf w_k\wedge\mathbf w_{k+1}=(3k+1)(k+1)-k(3k+4)=1\qquad(0\le k\le e-1).
\]
In the list,
\begin{gather*}
  (1,j-1)+(1,j+1)=2\,(1,j)\ \ (1\le j\le4e+1),\\
  (1,4e+1)+\mathbf w_1=5\mathbf a,\qquad
  \mathbf w_{k-1}+\mathbf w_{k+1}=2\mathbf w_k\ \ (1\le k\le e-1),\\
  \mathbf w_{e-1}+\mathbf u_3=\mathbf w_e,\qquad \mathbf w_e+\mathbf u_2=(e+1)\,\mathbf u_3,\\
  \mathbf u_3+\mathbf u_1=2\mathbf u_2,\qquad \mathbf u_2+\mathbf b=2\mathbf u_1 ,
\end{gather*}
where $(1,4e+2)=\mathbf a$. By \cref{lem:fans}\ref{lem:fans:T3}, the coefficients on the right are
minus the self-intersections, which gives those of \ref{lem:range:second}. Hence the list is a
unimodular fan between $(1,0)$ and $(0,1)$ that contains $\mathbf w_e$ and in which no other inner
ray is the sum of its two neighbors.

The fan of the second modification has the same property. It is constructed as in
\cref{lem:toric-step} for the ray $\mathbf w_e$ \textup{(}\cref{lem:second-stage}\ref{lem:second-stage:b}\textup{)}.
Each step subdivides the cone that contains $\mathbf w_e$ in its interior by the sum $\mathbf r$
of its two generators. If $\mathbf r\ne\mathbf w_e$, then $\mathbf w_e$ lies in the interior of
one of the two new cones, both of which have $\mathbf r$ as a generator, so the next step gives
$\mathbf r$ a new neighbor. Replacing a neighbor $\mathbf r_+$ of $\mathbf r$ by $\mathbf
r+\mathbf r_+$ adds $\mathbf r$ to the sum of the two neighbors of $\mathbf r$, so afterwards
$\mathbf r$ is not the sum of its neighbors.

A fan with this property is unique. On each side of $\mathbf w_e$, it is a unimodular subdivision of
the cone spanned by $(1,0)$ and $\mathbf w_e$, or by $\mathbf w_e$ and $(0,1)$, in which no
inner ray is the sum of its two neighbors. By \cref{lem:fans}\ref{lem:fans:T1}, such a
subdivision is the minimal one, because otherwise it is obtained from the minimal one by adding sums of
consecutive rays, and the ray added last is the sum of its two neighbors.
\end{proof}

\subsection{The coverings over the chains}

We use the neighborhoods $V_R$, $V_D$, $V_Q$, $V_2$, $V_B$ and $V_p$ of \cref{def:neighborhoods},
each with its fan $(\mathbf v_0,\dots,\mathbf v_{r+1})$.

\begin{lemma}\label{lem:lattices}
For each row of \cref{tab:lattices}, let $W$ be a connected component of the preimage of $V$ under
$\bar f$ that contains one of the points $z$ of that row. Then $W$ has degree $\iota_z$ over $V$, and
the sublattice $\Xi$ of \cref{lem:toric}\ref{lem:toric:a} is the lattice in the last column. It is
the only sublattice of index $\iota_z$ for which the ramification indices along the curves over $L_1$,
over $L_2$ and over the divisor of $\mathbf v_{r+1}$ are those of $\bar f$.
\end{lemma}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lllll}
\toprule
$V$ & points $z$ & $\iota_z$ & number & $\Xi$\\\midrule
$V_R$ & $\tL_1$ over $p_R$ & $3$ & $3e$ & $i\equiv j\pmod3$\\
$V_D$ & $\tL_1$ over $p_D$ & $e$ & $1$ & $i\equiv0\pmod e$\\
$V_D$ & $\tL_1$ over $p_D$ & $4e$ & $2$ & $i\equiv0\pmod{4e}$\\
$V_B$ & $\tL_1$ over $p_Q$ & $1$ & $6e-2$ & $\Z^2$\\
$V_Q$ & $\tL_1$ over $p_Q$ & $3e+2$ & $1$ & $j\equiv0\pmod{3e+2}$\\
$V_2$ & $\tL_2$ over $q_2$ & $1$ & $1$ & $\Z^2$\\
$V_2$ & $\tL_2$ over $q_2$ & $3e+1$ & $1$ & $i\equiv0\pmod{3e+1}$\\
$V_p$ & $\tL_2$ over $p$ & $2$ & $1$ & $\langle(1,0),(0,2)\rangle$\\
$V_p$ & $\tL_2$ over $p$ & $1$ & $3e$ & $\Z^2$\\
\bottomrule
\end{tabular}
\caption{The coverings over the chains of $L$ for the data $\mathfrak S(e)$. The third column is
the ramification index $\iota_z$ of $\hf|_{\tL_1}$ or $\hf|_{\tL_2}$ at the point, the fourth the
number of such points. A vector of $\Z^2$ is written $(i,j)$ with respect to $(\xi_\infty,\eta_\infty)$ over
$V_R$ and $V_D$ and with respect to $(\xi_Q,\eta_Q)$ over $V_B$, $V_Q$ and $V_2$. In the last two
rows, the coordinates are local coordinates at $p$ whose axes are $L_2$ and $D$, with $(1,0)$
the ray of $L_2$.}
\label{tab:lattices}
\end{table}

\begin{proof}
The degree of $W$ over $V$ is the ramification index $\iota_z$, which the data $\mathfrak S(e)$ give. A
lattice $\Xi$ of a given index is then determined by one or two vectors that it must contain,
namely the rays of the curves along which $\bar f$ is unramified.

By \cref{prop:shape}, the minimal compactification satisfies \ref{ass:F3}--\ref{ass:F6}. By the
values of $\mathfrak S(e)$, the points of $\tL_1$ and $\tL_2$ over the points where $L_1$ and $L_2$
meet other components of $L$ or $D$, with their indices, are those of the second, third and fourth columns. The numbers add up
to $m_1=9e$ over each of $p_R$, $p_D$, $p_Q$, and to $m_2=3e+2$ over $q_2$ and over $p$. As
$n_1=n_2=1$, the degrees of the components $W$ are the indices $\iota_z$, by
\cref{lem:canonical}\ref{lem:canonical:leaves}--\ref{lem:canonical:p}. For $V_p$, this is
\cref{lem:toric}\ref{lem:toric:a}, applied to the germ of $\tL_2$.

Over $V_R$, $V_D$ and $V_2$, the divisor of the last ray $\mathbf v_{r+1}$ is not a component of
$L$ and does not meet $D$ in the neighborhood. So $\bar f$ is unramified along it, and
$\mathbf v_{r+1}$ is primitive in $\Xi$ by \cref{lem:toric}\ref{lem:toric:a}. A sublattice of
index $\iota_z$ that contains a primitive vector $\mathbf r$ of $\Z^2$ is the set of the vectors
whose exterior product with $\mathbf r$ is divisible by $\iota_z$, because the exterior product
with $\mathbf r$ identifies $\Z^2/\Z\mathbf r$ with $\Z$. With $\mathbf r=\mathbf c$ for $V_R$ and
$\mathbf r=(0,1)$ for $V_D$ and $V_2$ \textup{(}\cref{lem:range}\textup{)}, this gives the first
three rows and the two rows of $V_2$. Over $V_Q$, the morphism $W\to V_Q$ is unramified along $\tL_1$ and along
$\tL_2$, so $\Xi$ contains $(1,0)$ and $(d_2,d_Q)$. These two vectors span the lattice of the
vectors $(i,j)$ with $d_Q\mid j$, and the quotient of $\Z^2$ by it is cyclic of order $d_Q$. A
cyclic group has only one subgroup of each index. As $3e+2$ divides $d_Q$, the lattice
$\{(i,j):j\equiv0\pmod{3e+2}\}$ contains both vectors and has index $3e+2$, so it is $\Xi$. For the component $W_p$ of $\bar f^{-1}(V_p)$ of
\cref{lem:canonical}\ref{lem:canonical:p}, $\Xi$ has index $2$ and contains $(1,0)$, because
$n_2=1$. The curve over $D$ in $W_p$ is the germ of $\tD$, along which the ramification index
is $n=2$, so $(0,1)\notin\Xi$. Hence $\Xi=\langle(1,0),(0,2)\rangle$. The components of degree $1$
are isomorphic to their images.
\end{proof}

\begin{lemma}\label{lem:start}
In the minimal compactification of $F$, the chain $H$ of \ref{ass:F1} and the chain $\Lambda$ of
\ref{ass:F7prime} are empty. The curve $\tD$ meets $\tL_2$ transversally in one point, which lies
over $p$, and meets no other component of $\hL$. The polynomial $Q$ extends to a morphism
$\hX\to\PP^1$, and $P$ has no pole along $\tD$.
\end{lemma}

\begin{proof}
The chains $H$ and $\Lambda$ are fibers of the minimal resolution $\hX\to\bar X$
\cite[Chapter~III, (6.2)]{BHPV}
\textup{(}\cref{lem:canonical}\ref{lem:canonical:p},\,\ref{lem:canonical:H}\textup{)}, so their
components have self-intersection at most $-2$. Their determinants are $d_H=1$ and $d_\Lambda=1$. A
linear chain with these self-intersections and determinant $1$ is empty
\cite[Lemma~\OBdet\,(e)]{PaperI}. Hence both are empty, and by \ref{ass:F1},
\ref{ass:F6} and \ref{ass:F7prime} the curve $\tD$ meets only $\tL_2$. The intersection is
transversal because $\hL$ has simple normal crossings \textup{(}\cref{prop:shape}\textup{)}. The
function $v=v'$ is a morphism from $X$ to $\PP^1$ \textup{(}\cref{subsec:range}\textup{)},
and $Q=v\circ\hf$. Finally, $\hf(\tD)=D$ is not
contained in $L$, so $P=u\circ\hf$ is finite at the general point of $\tD$.
\end{proof}

\subsection{The contraction}

We contract the boundary of the minimal compactification to a surface that satisfies the
conditions $(\mathrm A_e)$ of \cref{def:N}. One of these conditions concerns the type of a curve germ.

\begin{definition}\label{def:type}
Let $e\ge1$ be an integer, $d_2=3e+1$ and $d_D=4e$. If $e$ is not divisible by $3$, these are the
numbers $d_2$ and $d_D$ of $\mathfrak S(e)$ \textup{(}\cref{def:series}\textup{)}, which reappear in the
elliptic surface of \cref{sec:elliptic} and in the normal form of \cref{sec:plane}. Then $\gcd(d_2,d_D+1)=1$ and $d_2<d_D+1<2d_2$. A
unibranch germ of a curve at a point $y$ of a smooth surface is \emph{of type $(d_2,d_D+1)$} if it
has multiplicity $d_2$ and the single characteristic exponent $(d_D+1)/d_2$. That is, let
$(\xi_y,\eta_y)$ be local coordinates at $y$ such that $\xi_y$ vanishes to the order $d_2$ on the
germ. Then the germ has a parametrization $\xi_y=\tau^{d_2}$, $\eta_y=\sum_{i\ge d_2}a_i\tau^i$ in which
$d_D+1$ is the least $i$ with $a_i\ne0$ and $d_2\nmid i$.
\end{definition}

The exponent $d_D+1$ does not depend on the choice of the coordinates
\cite[Corollary~4.1.4]{Wall2004}. A germ of type $(d_2,d_D+1)$ is topologically equivalent to
$\{\xi_y^{d_2}=\eta_y^{d_D+1}\}$ \cite[Theorem~5.5.8]{Wall2004}. The multiplicity sequence of a
unibranch germ, the sequence of its multiplicities at $y$ and at the points infinitely near to $y$
on it, determines its characteristic exponents, and conversely \cite[Theorem~3.5.6]{Wall2004}.
The multiplicity sequence of a germ of type $(d_2,d_D+1)$ is
$d_2,e,e,e,1,\dots,1$, by the Euclidean algorithm $d_D+1=d_2+e$, $d_2=3\cdot e+1$, $e=e\cdot1$.
Conversely, by the same theorem, a unibranch germ with this multiplicity sequence is of type
$(d_2,d_D+1)$.

\begin{definition}\label{def:N}
Let $e$, $d_2$ and $d_D$ be as in \cref{def:type}. Here, $e$ may be divisible by $3$. Let $\tX''$ be a
smooth projective surface that contains $\Cd$ as an open subset, and let $P$,
$Q$ be polynomials on $\Cd$. We say that $(\tX'',P,Q)$ \emph{satisfies $(\mathrm A_e)$}
if the following hold.
\begin{enumerate}[label=\textup{(A\arabic*)}, ref=\textup{(A\arabic*)}]
\item\label{N1} $Q$ extends to a morphism $\tX''\to\PP^1$. The complement $\tX''\setminus\Cd$ is the
union of $11$ irreducible curves $\check\Theta_0$, $\check\Theta_i''$, $\check\Theta_i'$ \textup{(}$i=1,2,3$\textup{)},
$\check\Sigma_1$, $\check\Sigma_2$, $\check\Sigma_3$, $\check R_0$. All of them except $\check R_0$ are smooth
rational curves.
\item\label{N2} The polar divisor of $Q$ is
$\check\Phi_\infty=3\check\Theta_0+2\sum_i\check\Theta_i''+\sum_i\check\Theta_i'$. Its seven components have
self-intersection $-2$. They meet as in the Kodaira fiber of type $\mathrm{IV}^*$
\textup{(}\cite{Kodaira1963}, \cite[Chapter~V, Table~3]{BHPV}\textup{)}. The curve $\check\Theta_0$
meets $\check\Theta_i''$, and $\check\Theta_i''$ meets $\check\Theta_i'$, transversally in one point. The three
points of $\check\Theta_0$ are distinct, and there are no other intersections among the seven curves.
\item\label{N3} The curve $\check\Sigma_i$ meets $\check\Theta_i'$ transversally in one point and meets
no other boundary curve. Moreover, $\check\Sigma_1^2=\check\Sigma_2^2=-1$ and $\check\Sigma_3^2=-2$. The
orders of the poles of $P$ along $\check\Sigma_1$, $\check\Sigma_2$, $\check\Sigma_3$ are $d_D$,
$d_D$, $e$.
\item\label{N4} The curve $\check R_0$ meets the other boundary curves only in one point $\check r_0$ of
$\check\Theta_0$, which does not lie on any $\check\Theta_i''$, and $(\check R_0\cdot\check\Theta_0)=d_2$. The curve $\check R_0$
is unibranch at $\check r_0$, and its multiplicity sequence there is that of a germ of type
$(d_2,d_D+1)$ \textup{(}\cref{def:type}\textup{)}. The polynomial $P$ has no pole along $\check R_0$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:collapse}
Let $e$ be a positive integer not divisible by $3$, and let $F=(P,Q)$ be an Orevkov map with
the data $\mathfrak S(e)$. Then there are a smooth projective surface $\tX''\supset\Cd$
and a morphism $\hX\to\tX''$ that is the identity on $\Cd$ and a composition of contractions of
$(-1)$-curves contained in the polar divisor of $Q$, such that $(\tX'',P,Q)$ satisfies $(\mathrm A_e)$.
\end{proposition}

\begin{proof}
Over each chain of $L$, the boundary of $\hX$ is toric \textup{(}\cref{lem:toric}\textup{)}, and
Step~1 contracts it to the minimal unimodular fan that keeps the curves we need. On the resulting
surface $\tX'$, the chain from $\tL_2$ to $\tL_1$ and the twig at $\tL_2$ are contracted to a point of $\tL_1$, at which the image of $\tD$ acquires the
singular point of \ref{N4} (Step~2).

By \cref{lem:start}, $Q$ is a morphism from $\hX$ to $\PP^1$. It maps a $(-1)$-curve in its polar divisor
to the point $\infty$, so after its contraction $Q$ is still a morphism. All curves that we
contract lie over $L$, so $\Cd$ is not affected.

\emph{Step 1. The toric contractions.} Let $W$ be one of the components of \cref{lem:lattices}
that does not lie over $V_p$, let $\mathcal F=(\mathbf v_0,\dots,\mathbf v_{r+1})$ be the fan of
the corresponding neighborhood $V$, and let $\Xi$ be the sublattice of $W$. By
\cref{lem:toric}\ref{lem:toric:d}, the part of $\hX$ over $W$ is an open subset of the toric
surface, with respect to $\Xi$, of the fan $\mathcal F'$ obtained by subdividing each cone of
$\mathcal F$ minimally with respect to $\Xi$. On this surface, the coordinates of $V$
\textup{(}those of \cref{tab:lattices}\textup{)} vanish along the divisor of a vector $(i,j)$
primitive in $\Xi$ to the orders $i$ and $j$ \cite[\S3.3, Lemma on p.~61]{Fulton1993}. So, by
\cref{lem:range}\ref{lem:range:first},\,\ref{lem:range:poles}, $Q$ has a pole of order $i-j$
along this curve over $V_R$ and $V_D$, and of order $3i$ over $V_B$, $V_Q$ and $V_2$.

Choose some of the inner rays of $\mathcal F$, and let $\mathcal G$ be the fan obtained by
subdividing minimally, with respect to $\Xi$, each cone spanned by two consecutive rays among
$\mathbf v_0$, the chosen rays and $\mathbf v_{r+1}$. The fan $\mathcal F'$ contains the chosen
rays, so by \cref{lem:fans}\ref{lem:fans:T1} it contains every ray of $\mathcal G$ and refines
$\mathcal G$. Hence, by \cref{lem:fans}\ref{lem:fans:T1} again, we can contract $(-1)$-curves over
$W$ until the part over $W$ is an open subset of the toric surface of $\mathcal G$. The contracted
curves are the divisors of the rays of $\mathcal F'$ that are not rays of $\mathcal G$, and those
over different components $W$ are disjoint. \Cref{tab:contraction} lists our choices and the
resulting inner rays of $\mathcal G$. Over $V_Q$, we write $\mathbf a'=(1,3e+2)$,
$\mathbf b'=(0,3e+2)$ and $\mathbf w_k'=(3k+1)\mathbf a'+k\mathbf b'$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llll}
\toprule
over, index & chosen rays & inner rays of $\mathcal G$ & their divisors\\\midrule
$V_R$, $3$ & none & none & \\
$V_D$, $e$ & $(1,1)$ & $(3e,3e-2)$, $(2e,2e-1)$, $\mathbf s=(e,e)$ & $\check\Theta_3''$, $\check\Theta_3'$,
  $\check\Sigma_3$\\
$V_D$, $4e$ & $(1,1)$ & $(4e,4e-2)$, $(4e,4e-1)$, $\mathbf s=(4e,4e)$ & $\check\Theta_i''$,
  $\check\Theta_i'$, $\check\Sigma_i$\\
$V_B$, $1$ & none & none & \\
$V_Q$, $3e+2$ & none & $\mathbf a'$, $\mathbf w_k'$ \textup{(}$1\le k\le e-1$\textup{)} & $C_0$,
  $C_k$\\
$V_2$, $3e+1$ & none & none & \\
$V_2$, $1$ & all & $\mathbf u_3$, $\mathbf u_2$, $\mathbf u_1$ & $T_3$, $T_2$,
  $T_1$\\
\bottomrule
\end{tabular}
\caption{The toric contractions of Step~1 of the proof of \cref{prop:collapse}. In the third row,
$i=1,2$ for the two components of index $4e$.}
\label{tab:contraction}
\end{table}

We check the third column with \cref{lem:fans}\ref{lem:fans:T1},\,\ref{lem:fans:T3}. In each row, the
vectors listed lie in $\Xi$. Consecutive vectors among $\mathbf v_0$, the vectors listed and $\mathbf v_{r+1}$ have exterior
product equal to the index of $\Xi$, and no inner ray that is not chosen is the sum of its two
neighbors. Over $V_R$, $V_B$ and over $V_2$ with index $3e+1$, this is $\mathbf c\wedge\mathbf
w=3$, $(1,0)\wedge(0,1)=1$ and $(d_2,d_Q)\wedge\mathbf b=3e+1$. So the twig or branch at each of
these points is contracted to the point. Over $V_D$, the index of $\Xi$ is $e$ or $4e$, and the
vector of $\Xi$ on the ray $(1,1)$ of $E_X$ is $\mathbf s=(e,e)$ or $(4e,4e)$. For the index $e$, we have
$\mathbf w+(2e,2e-1)=2(3e,3e-2)$, $(3e,3e-2)+\mathbf s=2(2e,2e-1)$ and $(2e,2e-1)+(0,1)=2\mathbf
s$. For the index $4e$, we have $\mathbf w+(4e,4e-1)=2(4e,4e-2)$, $(4e,4e-2)+\mathbf s=2(4e,4e-1)$ and
$(4e,4e-1)+(0,1)=\mathbf s$. Over $V_Q$, the vectors $(1,0)$ and $\mathbf b'$ form a basis of
$\Xi$, $\mathbf a'=(1,0)+\mathbf b'$ and $(d_2,d_Q)=(3e+1)\mathbf a'+e\mathbf b'$. So the
computation in the proof of \cref{lem:range}\ref{lem:range:second} applies with $\mathbf a'$,
$\mathbf b'$ in place of $\mathbf a$, $\mathbf b$. Here, $(1,0)+\mathbf w_1'=5\mathbf a'$
\textup{(}$(1,0)+(d_2,d_Q)=5\mathbf a'$ if $e=1$\textup{)}. Over $V_2$ with index $1$, $W$ is
isomorphic to $V_2$ and $\mathcal G=\mathcal F$. These sums give, by
\cref{lem:fans}\ref{lem:fans:T3}, the self-intersections of the divisors in
\cref{fig:series-xprime}: $-2$ for the divisor of $\mathbf s$ for the index $e$ and $-1$ for the index $4e$, $-5$
for $C_0$, $-(e+1)$ for $T_3$, and $-2$ for the others.

All contracted curves lie in the polar divisor of $Q$. Over $V_R$, they are divisors of linear
combinations of $\mathbf c$ and $\mathbf w$ with positive coefficients, along which the order $i-j$
of the pole is $3$ times the coefficient of $\mathbf w$. Over $V_D$, they are divisors of linear
combinations of $\mathbf w$ and $\mathbf s$ with positive coefficients, where $i-j$ is $3$ times
the coefficient of $\mathbf w$. The cone spanned by $\mathbf s$ and $(0,1)$ is a cone of
$\mathcal F$ that is unimodular with respect to $\Xi$, so it contains no ray of $\mathcal F'$.
Over $V_B$, $V_Q$ and $V_2$, they are divisors of vectors $(i,j)$ with $i>0$, along which the order
of the pole is $3i$.

\emph{The surface $\tX'$.} Let $\tX'$ be the surface obtained by Step~1. By \cref{prop:shape} and
\cref{lem:start}, the components of $\hL$ are $\tL_1$, $\tL_2$, $\tD$ and the components of the
branches over the components $W$ of Step~1. No branch is attached at the points of $\tL_2$ over
$p$ other than the point of $\tD$ \textup{(}\cref{lem:canonical}\ref{lem:canonical:p}\textup{)}.
Hence the boundary of $\tX'$ consists of the $e+15$ curves of \cref{fig:series-xprime}, and they
meet as shown there. The three points of $\tL_1$ at which the
curves $\check\Theta_i''$ are attached and the point at which $C_0$ is attached are distinct. By
Step~1, $Q$ has poles of the orders
\begin{gather*}
  3 \text{ along } \tL_1 \text{ and } C_0;\quad 2,\ 1,\ 0 \text{ along } \check\Theta_i'',\ \check\Theta_i',\
  \check\Sigma_i;\quad 3(3k+1) \text{ along } C_k;\\
  3(3e+1) \text{ along } \tL_2;\quad 9,\ 6,\ 3 \text{ along } T_3,\ T_2,\
  T_1;\quad 0 \text{ along } \tD;
\end{gather*}
for $\tL_1$ and $\tL_2$, these are the orders of $v$ along $L_1$ and $L_2$, because $n_1=n_2=1$.
The curves $T_j$ have the self-intersections of the components of $\gtwo$
\textup{(}\cref{lem:range}\ref{lem:range:second}\textup{)}. Let $\check\Phi'$ be the polar divisor of
$Q$ on $\tX'$. It is a fiber of $Q$, so $\check\Phi'\cdot\tL_1=\check\Phi'\cdot\tL_2=0$. The curves that
meet $\tL_1$ are $\check\Theta_1''$, $\check\Theta_2''$, $\check\Theta_3''$, with coefficient $2$ in $\check\Phi'$, and
$C_0$, with coefficient $3$. The curves that meet $\tL_2$ are $C_{e-1}$
with coefficient $3(3e-2)$, $T_3$, with coefficient $9$, and $\tD$,
with coefficient $0$ \textup{(}\cref{fig:series-xprime}\textup{)}. Hence
\[
  3\tL_1^2+3\cdot2+3=0,\qquad 3(3e+1)\,\tL_2^2+3(3e-2)+9=0 ,
\]
and $\tL_1^2=-3$, $\tL_2^2=-1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=3pt}},
  sm/.style={font=\scriptsize},
  nm/.style={font=\small},
]
\def\lab#1#2#3#4#5{%
  \node[v] at (#1) {};
  \node[nm,#4] at (#1) {#2};
  \node[sm,#5] at (#1) {#3};
}
\coordinate (L1) at (0,0);
\foreach \i/\y in {1/1.1,2/0,3/-1.1}{
  \coordinate (A\i) at (-1.2,\y);
  \coordinate (B\i) at (-2.4,\y);
  \coordinate (S\i) at (-3.6,\y);
  \draw (L1) -- (A\i) -- (B\i) -- (S\i);
}
\lab{A1}{$\check\Theta_1''$}{}{above=1pt}{below=1pt}
\node[sm] at ($(A1)+(-0.32,-0.24)$) {$-2$};
\lab{B1}{$\check\Theta_1'$}{$-2$}{above=1pt}{below=1pt}
\lab{S1}{$\check\Sigma_1$}{$-1$}{above=1pt}{below=1pt}
\lab{A2}{$\check\Theta_2''$}{$-2$}{above=1pt}{below=1pt}
\lab{B2}{$\check\Theta_2'$}{$-2$}{above=1pt}{below=1pt}
\lab{S2}{$\check\Sigma_2$}{$-1$}{above=1pt}{below=1pt}
\lab{A3}{}{$-2$}{above=1pt}{below=1pt}
\node[nm] at ($(A3)+(-0.3,0.3)$) {$\check\Theta_3''$};
\lab{B3}{$\check\Theta_3'$}{$-2$}{above=1pt}{below=1pt}
\lab{S3}{$\check\Sigma_3$}{$-2$}{above=1pt}{below=1pt}

\coordinate (C0) at (1.0,0);
\coordinate (W1) at (2.0,0);
\coordinate (We) at (3.3,0);
\coordinate (L2) at (4.3,0);
\draw (L1) -- (C0) -- (W1);
\draw[dashed] (W1) -- (We);
\draw (We) -- (L2);
\lab{L1}{$\tL_1$}{$-3$}{above right=1pt and -3pt}{below right=1pt and -3pt}
\lab{C0}{$C_0$}{$-5$}{above=1pt}{below=1pt}
\node[v] at (W1) {};
\node[v] at (We) {};
\node[nm,above=1pt] at (W1) {$C_1$};
\node[nm,above=1pt] at (We) {$C_{e-1}$};
\draw[br] (We) -- (W1) node[midway,below=6pt,sm,align=center] {$e-1$ curves,\\ each $-2$};

\coordinate (T3) at (5.4,0.8);
\coordinate (T2) at (6.8,0.8);
\coordinate (T1) at (7.95,0.8);
\coordinate (D)  at (5.4,-0.8);
\draw (L2) -- (T3) -- (T2) -- (T1);
\draw (L2) -- (D);
\lab{L2}{$\tL_2$}{$-1$}{above=1pt}{below left=1pt and -1pt}
\lab{T3}{$T_3$}{}{above=1pt}{below=1pt}
\node[sm] at ($(T3)+(0.42,-0.26)$) {$-(e+1)$};
\lab{T2}{$T_2$}{$-2$}{above=1pt}{below=1pt}
\lab{T1}{$T_1$}{$-2$}{above=1pt}{below=1pt}
\lab{D}{$\tD$}{}{right=1pt}{below=1pt}
\end{tikzpicture}
\caption{The boundary of the surface $\tX'$ in the proof of \cref{prop:collapse}. Names are above
the vertices and self-intersections below them. All intersections are transversal, in one point.
The self-intersection of $\tD$ is not needed.}
\label{fig:series-xprime}
\end{figure}

\emph{Step 2. From $\tX'$ to $\tX''$.} We contract, in this order, $\tL_2$, $C_{e-1}$,
\dots, $C_1$, $T_3$, $T_2$, $T_1$, $C_0$
\textup{(}\cref{fig:series-collapse}\textup{)}. When a $(-1)$-curve is contracted, the
intersection number of two curves that meet it increases by the product of their intersection
numbers with it. The self-intersection of a curve that meets it increases by the square of its
intersection number with it. Just before its contraction, each of $\tL_2$, $C_{e-1}$,
\dots, $C_1$ is a $(-1)$-curve that meets the next curve of the chain toward $C_0$, $T_3$ and $\tD$ with multiplicity $1$. So these $e$ contractions make
$T_3$ a $(-1)$-curve with $T_3\cdot\tD=e$, and they leave $C_0^2=-4$ and
$C_0\cdot T_3=C_0\cdot\tD=1$. Each of the contractions of $T_3$,
$T_2$, $T_1$ makes the next of these curves a $(-1)$-curve that meets $\tD$
with multiplicity $e$, and increases $C_0^2$ by $1$ and $C_0\cdot\tD$ by $e$. Then $C_0^2=-1$ and
$C_0\cdot\tD=1+3e=d_2$. Hence each of these curves is, just before its contraction, a $(-1)$-curve
\textup{(}\cref{tab:blowdown}\textup{)} in the polar divisor of $Q$, so it can be contracted by Castelnuovo's
criterion \cite[Chapter~V, Theorem~5.7]{Hartshorne1977}. Let $\tX''$ be the resulting surface,
$\check\Theta_0$ the image of $\tL_1$, $\check R_0$ the image of $\tD$, and $\check r_0$ the point to which $C_0$ is
contracted.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llll}
\toprule
curve & on $\tX'$ & at its contraction & intersection with $\tD$\\\midrule
$\tL_2$ & $-1$ & $-1$ & $1$\\
$C_k$ \textup{(}$k=e-1,\dots,1$\textup{)} & $-2$ & $-1$ & $1$\\
$T_3$ & $-(e+1)$ & $-1$ & $e$\\
$T_2$, $T_1$ & $-2$ & $-1$ & $e$\\
$C_0$ & $-5$ & $-1$ & $3e+1$\\
\bottomrule
\end{tabular}
\caption{The contractions of Step~2 of the proof of \cref{prop:collapse}, in their order. The
second column is the self-intersection on $\tX'$ \textup{(}\cref{fig:series-xprime}\textup{)},
and the third the self-intersection just before the contraction of the curve, where each earlier contracted curve that meets it
has added $1$. The last column is the intersection number with the image of $\tD$ just before the
contraction.}
\label{tab:blowdown}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  sm/.style={font=\scriptsize},
  nm/.style={font=\small},
  ttl/.style={font=\small,anchor=west},
]
\def\lab#1#2#3#4#5{%
  \node[v] at (#1) {};
  \node[nm,#4] at (#1) {#2};
  \node[sm,#5] at (#1) {#3};
}
\begin{scope}
\node[ttl] at (-0.3,1.9) {(1) after $\tL_2,C_{e-1},\dots,C_1$};
\coordinate (L1) at (0,0);
\coordinate (C0) at (1.2,0);
\coordinate (D)  at (2.8,0);
\coordinate (T3) at (2.0,1.0);
\coordinate (T2) at (3.1,1.0);
\coordinate (T1) at (4.2,1.0);
\draw (L1) -- (C0) -- (T3) -- (T2) -- (T1);
\draw (C0) -- (D);
\draw (T3) -- node[sm,right] {$e$} (D);
\lab{L1}{$\tL_1$}{$-3$}{above=1pt}{below=1pt}
\lab{C0}{$C_0$}{$-4$}{above left=0pt and -2pt}{below=1pt}
\lab{T3}{$T_3$}{$-1$}{above=1pt}{left=2pt}
\lab{T2}{$T_2$}{$-2$}{above=1pt}{below=1pt}
\lab{T1}{$T_1$}{$-2$}{above=1pt}{below=1pt}
\lab{D}{$\tD$}{}{right=1pt}{below=1pt}
\end{scope}

\begin{scope}[xshift=6.6cm]
\node[ttl] at (-0.3,1.9) {(2) after $T_3,T_2,T_1$};
\coordinate (L1) at (0,0);
\coordinate (C0) at (1.2,0);
\coordinate (D)  at (3.8,0);
\draw (L1) -- (C0);
\draw (C0) -- node[sm,above] {$d_2=3e+1$} (D);
\lab{L1}{$\tL_1$}{$-3$}{above=1pt}{below=1pt}
\lab{C0}{$C_0$}{$-1$}{above=1pt}{below=1pt}
\lab{D}{$\tD$}{}{above=1pt}{below=1pt}
\end{scope}

\begin{scope}[yshift=-3.3cm,xshift=3.9cm]
\node[ttl] at (-4.2,1.85) {(3) after $C_0$: the surface $\tX''$, conditions $(\mathrm A_e)$};
\coordinate (T0) at (0,0);
\foreach \i/\y in {1/1.0,2/0,3/-1.0}{
  \coordinate (A\i) at (-1.3,\y);
  \coordinate (B\i) at (-2.6,\y);
  \coordinate (S\i) at (-3.9,\y);
  \draw (T0) -- (A\i) -- (B\i) -- (S\i);
}
\lab{A1}{$\check\Theta_1''$}{}{above=1pt}{below=1pt}
\node[sm] at ($(A1)+(-0.32,-0.24)$) {$-2$};
\lab{B1}{$\check\Theta_1'$}{$-2$}{above=1pt}{below=1pt}
\lab{S1}{$\check\Sigma_1$}{$-1$}{above=1pt}{below=1pt}
\lab{A2}{$\check\Theta_2''$}{$-2$}{above=1pt}{below=1pt}
\lab{B2}{$\check\Theta_2'$}{$-2$}{above=1pt}{below=1pt}
\lab{S2}{$\check\Sigma_2$}{$-1$}{above=1pt}{below=1pt}
\lab{A3}{}{$-2$}{above=1pt}{below=1pt}
\node[nm] at ($(A3)+(-0.3,0.3)$) {$\check\Theta_3''$};
\lab{B3}{$\check\Theta_3'$}{$-2$}{above=1pt}{below=1pt}
\lab{S3}{$\check\Sigma_3$}{$-2$}{above=1pt}{below=1pt}
\coordinate (R) at (2.4,0);
\draw (T0) -- node[sm,above,pos=0.6] {$d_2$, at $\check r_0$} (R);
\lab{T0}{$\check\Theta_0$}{$-2$}{above right=1pt and -3pt}{below right=1pt and -3pt}
\lab{R}{$\check R_0$}{}{above=1pt}{below=1pt}
\node[sm,below right=2pt and -6pt,align=left] at (R) {unibranch at $\check r_0$,\\ of type $(d_2,d_D+1)$,\\ $d_D=4e$};
\end{scope}
\end{tikzpicture}
\caption{Step~2 of the proof of \cref{prop:collapse}. The chains $\check\Theta_i''$, $\check\Theta_i'$,
$\check\Sigma_i$ at $\tL_1$ are drawn only in (3). A number on an edge is an intersection number
other than $1$.}
\label{fig:series-collapse}
\end{figure}

\emph{The conditions $(\mathrm A_e)$.} \ref{N1} The boundary of $\tX''$ consists of $\check\Theta_0$, $\check\Theta_i''$,
$\check\Theta_i'$, $\check\Sigma_i$ and $\check R_0$. The components of $\hL$ are smooth rational curves
\cite[Lemma~\OBcommon\,(b)]{PaperI}. In Step~1, the boundary curves that are
kept are divisors of rays of toric surfaces, and they remain smooth. In Step~2, the only curve
other than $\tD$ that is kept and meets a contracted curve is $\tL_1$, and it meets only $C_0$,
transversally in one point. So all boundary curves of $\tX''$ except $\check R_0$ are smooth rational
curves.

\ref{N2} By the orders of the poles of $Q$ on $\tX'$, its polar divisor on $\tX''$ is
$\check\Phi_\infty=3\check\Theta_0+2\sum_i\check\Theta_i''+\sum_i\check\Theta_i'$. The curves $\check\Theta_i''$, $\check\Theta_i'$
have self-intersection $-2$, and $\check\Theta_0^2=\tL_1^2+1=-2$.

\ref{N3} The intersections and self-intersections are those of \cref{fig:series-xprime}. The
curves $\check\Sigma_1$, $\check\Sigma_2$, $\check\Sigma_3$ are the divisors of the vectors
$(4e,4e)$, $(4e,4e)$, $(e,e)$ with respect to $(\xi_\infty,\eta_\infty)$.
As in Step~1, $P=u\circ\hf$ has a pole of order $i$ along the divisor of $(i,j)$
\textup{(}\cref{lem:range}\ref{lem:range:first}\textup{)}, that is, of the orders $4e$, $4e$, $e$
along them.

\ref{N4} On $\tX'$, the curve $\tD$ meets only $\tL_2$, and all curves from $\tL_2$ to $C_0$ are
contracted to $\check r_0$. So $\check R_0$ meets the other boundary curves only at $\check r_0$, which is not one of the
points at which the curves $\check\Theta_i''$ are attached, and $(\check R_0\cdot\check\Theta_0)=1+3e=d_2$. As $\tD$ is
smooth and irreducible and meets the contracted curves in one point, $\check R_0$ is unibranch at $\check r_0$.
Reading \cref{tab:blowdown} backwards, the multiplicities of $\check R_0$ at $\check r_0$ and at the points
infinitely near to it are $d_2$, $e$, $e$, $e$, $1,\dots,1$. This is the multiplicity sequence of
a germ of type $(d_2,d_D+1)$. That $P$ has no pole along $\check R_0$ is part of \cref{lem:start}.
\end{proof}
\section{The elliptic surface}\label{sec:elliptic}

This section turns a surface that satisfies the conditions $(\mathrm A_e)$ of \cref{def:N} into a
rational elliptic surface with the conditions $(\mathrm{Cf}_e)$ of \cref{def:C}. In this section and the next two, $e$ is a
positive integer, $d_2=3e+1$ and $d_D=4e$, as in \cref{def:type}.

\subsection{The conditions \texorpdfstring{$(\mathrm{Cf}_e)$}{(Cf\_e)}}\label{subsec:config-C}

We describe the elliptic surface by a list of conditions, $(\mathrm{Cf}_e)$, and collect the facts on
rational elliptic surfaces that the proofs use.

\begin{definition}\label{def:C}
Let $S_0$ be a smooth projective surface with a morphism $t\colon S_0\to\PP^1$, let $O$,
$\Sigma_1$, $\Sigma_2$ be curves on $S_0$ and $g$ a rational function on $S_0$. We say that
$(S_0,t,O,\Sigma_1,\Sigma_2,g)$ \emph{satisfies $(\mathrm{Cf}_e)$} if \ref{C1}--\ref{C6}
hold.
\begin{enumerate}[label=\textup{(Cf\arabic*)}, ref=\textup{(Cf\arabic*)}]
\item\label{C1} $t\colon S_0\to\PP^1$ is a relatively minimal rational elliptic surface with the
section $O$, and the fiber $\Phi_\infty$ over $t=\infty$ is of Kodaira type $\mathrm{IV}^*$
\textup{(}\cite{Kodaira1963}, \cite[Chapter~V, Table~3]{BHPV}\textup{)}.
We write $\Theta_0$ for its \emph{central component}, the component of multiplicity $3$. The other
six components form three \emph{arms}. For $i=1,2,3$, the $i$-th arm consists of a component $\Theta_i''$ of
multiplicity $2$ that meets $\Theta_0$ and a component $\Theta_i'$ of multiplicity $1$ that meets
$\Theta_i''$. The section $O$ passes through $\Theta_3'$.
\item\label{C2} $\Sigma_1$ and $\Sigma_2$ are sections. The curves $\Sigma_1$, $\Sigma_2$ and $O$ are
pairwise disjoint. The section $\Sigma_1$ passes through $\Theta_1'$ and $\Sigma_2$ through $\Theta_2'$.
\item\label{C3} The polar divisor of $g$ on $S_0\setminus\Phi_\infty$ is at most
$d_D\Sigma_1+d_D\Sigma_2+eO$.
\item\label{C4} Let $\omega$ be a rational $2$-form on $S_0$ that is regular and has no zeros on
$S_0\setminus\Phi_\infty$, and $h=(dg\wedge dt)/\omega$. Then there is a reduced irreducible
curve $R_0$ in $S_0\setminus\Phi_\infty$ that does not meet $\Sigma_1$ such that, on
$S_0\setminus\Phi_\infty$,
\begin{equation}\label{eq:divh}
  \operatorname{div}(h)=R_0-(d_D+1)(\Sigma_1+\Sigma_2)-(e+1)\,O .
\end{equation}
\item\label{C5} The closure of $R_0$ in $S_0$, which we also denote by $R_0$, meets $\Phi_\infty$ in
exactly one point $r_0$, which lies on $\Theta_0$ and on no other component. The curve $R_0$ is unibranch at
$r_0$, its intersection number with $\Theta_0$ is $d_2$, and its germ at $r_0$ is of type $(d_2,d_D+1)$
\textup{(}\cref{def:type}\textup{)}.
\item\label{C6} The curve $R_0$ meets $O$ in $S_0\setminus\Phi_\infty$ in exactly one point
$s_0$, and its multiplicity at $s_0$ is $e$. The normalization of $R_0$ is $\PP^1$.
\end{enumerate}
\end{definition}

In the complement of $\Phi_\infty\cup\Sigma_1\cup\Sigma_2\cup O$, the zero set of $h$ is the set
of the critical points of the map $(g,t)$. We call $R_0$ the \emph{critical curve} of
$(g,t)$. The equalities $R_0\cdot\Sigma_2=0$ and $R_0\cdot O=e$ follow from \ref{C1}--\ref{C5}
\textup{(}\cref{lem:orders-plane}\textup{)}.

\begin{lemma}\label{lem:S0}
Let $t\colon S_0\to\PP^1$ be a relatively minimal rational elliptic surface with a section $O$,
let $\Phi$ be the class of a fiber and $\Phi_\infty$ a fiber.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:S0:a} $K_{S_0}=-\Phi$, $K_{S_0}^2=0$, and the Picard number of $S_0$ is $10$.
\item\label{lem:S0:b} Every section $\Sigma$ of $t$ satisfies $\Sigma^2=-1$.
\item\label{lem:S0:c} There is a rational $2$-form on $S_0$ with divisor $-\Phi_\infty$. Every
rational $2$-form on $S_0$ that is regular and has no zeros on $S_0\setminus\Phi_\infty$ is a
constant multiple of it.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:S0:a} This is the canonical bundle formula
\cite[Chapter~V, (12.1) Theorem and (12.3) Corollary]{BHPV}, because a fibration with a section
has no multiple fibers and $\chi(\mathcal O_{S_0})=1$ for a rational surface. Then
$K_{S_0}^2=\Phi^2=0$. For a rational surface, the Picard number is $10-K^2$, where $K$ is a
canonical divisor. A rational surface admits a birational morphism to a relatively minimal model
\cite[Chapter~V, Theorem~5.8]{Hartshorne1977}, which is $\PP^2$ or a rational ruled surface other than $\mathbb F_1$ \cite[Chapter~V,
Example~5.8.2 and Remark~5.8.4]{Hartshorne1977}. These have the Picard numbers $1$ and $2$
\cite[Chapter~II, Corollary~6.17, and Chapter~V, Proposition~2.3]{Hartshorne1977} and
$K^2=9$ and $8$ \cite[Chapter~V, Example~1.4.4 and Corollary~2.11]{Hartshorne1977}. The morphism
is a composition of blow-ups of points \cite[Chapter~V, Corollary~5.4]{Hartshorne1977}, and each
blow-up raises the Picard number by $1$ and lowers $K^2$ by $1$ \cite[Chapter~V, Propositions~3.2
and~3.3]{Hartshorne1977}. Hence the Picard number of $S_0$ is $10-K_{S_0}^2=10$.
\ref{lem:S0:b} A section is a smooth rational curve with $\Phi\cdot\Sigma=1$, so
$\Sigma^2=-2-K_{S_0}\cdot\Sigma=-1$ by the adjunction formula \cite[Chapter~V, Proposition~1.5]{Hartshorne1977}.
\ref{lem:S0:c} The divisor $-\Phi_\infty$ is a canonical divisor by \ref{lem:S0:a}, so it is the
divisor of a rational $2$-form. This form is regular and has no zeros on
$S_0\setminus\Phi_\infty$. The quotient of two forms as in \ref{lem:S0:c} is a rational function
on $S_0$ whose divisor is supported on $\Phi_\infty$ and has intersection number $0$ with every
component of $\Phi_\infty$. By Zariski's lemma \cite[Chapter~III, (8.2) Lemma]{BHPV}, this divisor is a
multiple of $\Phi_\infty$, and its intersection number $0$ with $O$ shows that it is $0$.
\end{proof}

By \cref{lem:S0}\ref{lem:S0:c}, the form $\omega$ in \ref{C4}, and with it $h$, is determined up to
a constant factor.

\subsection{From \texorpdfstring{$(\mathrm A_e)$ to $(\mathrm{Cf}_e)$}{(A\_e) to (Cf\_e)}}\label{subsec:N-to-C}

We now construct the elliptic surface.

\begin{theorem}\label{thm:elliptic}
Let $(\tX'',P,Q)$ satisfy $(\mathrm A_e)$ of \cref{def:N}, and let the Jacobian
determinant of $P$ and $Q$ be a non-zero constant. Then $\tX''$ is the blow-up of a
smooth projective surface $S_0$ at one point $s_0$, and the morphism $Q$ factors through a
morphism $t\colon S_0\to\PP^1$. With $O$ the image of $\check\Sigma_3$, with $\Sigma_i$ the image
of $\check\Sigma_i$ \textup{(}$i=1,2$\textup{)} and with $g=P$, the tuple
$(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfies $(\mathrm{Cf}_e)$.
\end{theorem}

\begin{proof}
The sections $\check\Sigma_i$ show that the general fiber of $Q$ is connected. The canonical
class shows that this fiber has genus $1$ and that one contraction of a $(-1)$-curve leads to a
relatively minimal model. The order of $dP\wedge dQ$ along the boundary then gives the divisor
of $h$.

The form $dP\wedge dQ$ has neither zeros nor poles on $\Cd$. The $11$ boundary curves form
a basis of $\Pic(\tX'')$, because the complement of their union is $\Cd$, on which every divisor
is principal and every unit is constant.

\emph{(1) The fibers.} Let $\check\Phi$ be the class of a fiber of $Q\colon\tX''\to\PP^1$. By \ref{N2} and
\ref{N3}, $\check\Phi\cdot\check\Sigma_i=\check\Phi_\infty\cdot\check\Sigma_i=1$. Hence the general fiber is
connected \textup{(}the degree of the Stein factorization \cite[Chapter~III,
Corollary~11.5]{Hartshorne1977} of $Q$ is at most $\check\Phi\cdot\check\Sigma_1$\textup{)}, and the
curves $\check\Sigma_i$ are sections. The components of $\check\Phi_\infty$ are smooth rational curves of self-intersection $-2$,
so $K_{\tX''}\cdot\check\Theta=0$ for each of them by the adjunction formula. Hence
$K_{\tX''}\cdot\check\Phi=K_{\tX''}\cdot\check\Phi_\infty=0$, and $\check\Phi^2=0$, so the general fiber is a smooth curve
of genus $1$. By \ref{N4}, $\check\Phi\cdot\check R_0=3\,(\check R_0\cdot\check\Theta_0)=3d_2$.

\emph{(2) One contraction.} The surface $\tX''$ is rational and its Picard number is $11$, so
$K_{\tX''}^2=10-11=-1$ \textup{(}proof of \cref{lem:S0}\ref{lem:S0:a}\textup{)}. Let $\pi\colon\tX''\to S_0$ be the relatively minimal model of
$Q\colon\tX''\to\PP^1$ \cite[Chapter~III, (8.4)]{BHPV}, and $t\colon S_0\to\PP^1$ the induced fibration. Then $S_0$ is a relatively
minimal rational elliptic surface with a section, so $K_{S_0}=-\Phi$ and $K_{S_0}^2=0$ by
\cref{lem:S0}\ref{lem:S0:a}.
As $\pi$ is a composition of blow-ups of points, each of which lowers $K^2$ by $1$
\textup{(}proof of \cref{lem:S0}\ref{lem:S0:a}\textup{)}, it is the blow-up of exactly one point
$s_0$. Its exceptional curve $\check G$ is a component of a
fiber and has self-intersection $-1$. As the components of $\check\Phi_\infty$ have self-intersection
$-2$, the curve $\check G$ lies in a fiber over a finite value of $t$ and does not meet $\check\Phi_\infty$.
It is not a boundary curve, because the sections and $\check R_0$ are not contained in fibers. So $\check G$
meets $\Cd$. We have $K_{\tX''}=\pi^*K_{S_0}+\check G=-\check\Phi+\check G$, and the adjunction formula
$K_{\tX''}\cdot\check\Sigma_i=-2-\check\Sigma_i^2$ gives
\begin{equation}\label{eq:Esigma}
  \check G\cdot\check\Sigma_i=K_{\tX''}\cdot\check\Sigma_i+\check\Phi\cdot\check\Sigma_i=-1-\check\Sigma_i^2,
  \qquad \check G\cdot\check\Sigma_1=\check G\cdot\check\Sigma_2=0,\quad \check G\cdot\check\Sigma_3=1 .
\end{equation}

\emph{(3) \ref{C1} and \ref{C2}.} The morphism $\pi$ is an isomorphism near $\check\Phi_\infty$, so the
fiber of $S_0$ over $t=\infty$ is of type $\mathrm{IV}^*$ by \ref{N2}.
Its components $\Theta_0$, $\Theta_i''$, $\Theta_i'$ are the images of $\check\Theta_0$,
$\check\Theta_i''$, $\check\Theta_i'$. The curves
$O=\pi(\check\Sigma_3)$ and $\Sigma_i=\pi(\check\Sigma_i)$ are sections, and by
\eqref{eq:Esigma}, $s_0\in O$ and $s_0\notin\Sigma_1\cup\Sigma_2$. The curves $\check\Sigma_i$
are pairwise disjoint in $\tX''$ by \ref{N3}, and only $\check\Sigma_3$ meets $\check G$. So $\Sigma_1$,
$\Sigma_2$, $O$ are pairwise disjoint. By \ref{N3}, $\Sigma_i$ passes through $\Theta_i'$ and $O$
through $\Theta_3'$.

\emph{(4) \ref{C3}.} The function $g=P$ is regular on $\Cd$. Its poles on
$\tX''\setminus\check\Phi_\infty$ lie along the boundary curves $\check\Sigma_1$, $\check\Sigma_2$,
$\check\Sigma_3$, $\check R_0$. By \ref{N3} and \ref{N4}, its polar divisor there is
$d_D\check\Sigma_1+d_D\check\Sigma_2+e\check\Sigma_3$, and on $S_0\setminus\Phi_\infty$ it is
$d_D\Sigma_1+d_D\Sigma_2+eO$.

\emph{(5) The divisor of $dP\wedge dQ$.} The divisor of $dP\wedge dQ$ on $\tX''$ is supported on the boundary
and represents $K_{\tX''}$. The coefficient of $\check G$ is $0$, because $\check G$ meets $\Cd$. At a general
point of $\check\Sigma_i$, the restriction of $Q$ to $\check\Sigma_i$ is a local coordinate,
because $\check\Sigma_i$ is a section. Let $\tilde\xi_z$ be a local equation of $\check\Sigma_i$ at such
a point $z$. By (4), $P=\tilde\xi_z^{-d_D}\cdot(\text{unit})$ for $i=1,2$ and $P=\tilde\xi_z^{-e}\cdot(\text{unit})$
for $i=3$. So $dP\wedge dQ$ has a pole of order exactly $d_D+1$ along $\check\Sigma_1$ and
$\check\Sigma_2$, and $e+1$ along $\check\Sigma_3$. Let $o$ be the order of $dP\wedge dQ$ along $\check R_0$. Then
\[
  K_{\tX''}=o\check R_0-(d_D+1)(\check\Sigma_1+\check\Sigma_2)-(e+1)\,\check\Sigma_3
  +(\text{a combination of the components of }\check\Phi_\infty) .
\]
By (1), $K_{\tX''}\cdot\check\Phi=0$, and $\check\Phi$ has intersection number $0$ with the components of
$\check\Phi_\infty$. Hence, as $2(d_D+1)+(e+1)=3d_2$,
\[
  o\cdot3d_2-3d_2=0,\qquad\text{so}\quad o=1 .
\]

\emph{(6) \ref{C4} and \ref{C5}.} By \cref{lem:S0}\ref{lem:S0:c}, there is a rational $2$-form
$\omega$ on $S_0$ with divisor $-\Phi_\infty$. The form $\pi^*\omega$ vanishes to the order $1$ along $\check G$.
By (5), the divisor of $h=(dP\wedge dQ)/\pi^*\omega$ on $\tX''\setminus\check\Phi_\infty$ is
$\check R_0-(d_D+1)(\check\Sigma_1+\check\Sigma_2)-(e+1)\,\check\Sigma_3-\check G$. Let $R_0=\pi(\check R_0)\setminus\Phi_\infty$, a reduced irreducible
curve. The image of this divisor on $S_0\setminus\Phi_\infty$ is \eqref{eq:divh}. As $\check R_0\cap\check\Sigma_1=\emptyset$
and $\check G\cap\check\Sigma_1=\emptyset$, the curve $R_0$ does not meet $\Sigma_1$. This is \ref{C4}.
The closure of $R_0$, also written $R_0$ as in \ref{C5}, is $\pi(\check R_0)$. As $\pi$ is an
isomorphism near $\check\Phi_\infty$, \ref{N4} gives \ref{C5}, with $r_0=\pi(\check r_0)$. The germ of $R_0$ at $r_0$ is of type $(d_2,d_D+1)$ because its
multiplicity sequence is that of such a germ \textup{(}the paragraph after
\cref{def:type}\textup{)}.

\emph{(7) \ref{C6}.} By \ref{N3}, $\check R_0\cap\check\Sigma_3=\emptyset$, so $R_0\cap O\subset\{s_0\}$,
and the multiplicity of $R_0$ at $s_0$ is $\check R_0\cdot\check G$. As $\check G$ is a $(-1)$-curve,
$K_{\tX''}\cdot\check G=-1$. By (5), \eqref{eq:Esigma} and $\check G\cdot\check\Theta=0$ for the components $\check\Theta$
of $\check\Phi_\infty$,
\[
  -1=K_{\tX''}\cdot\check G=\check R_0\cdot\check G-(e+1),\qquad\text{so}\quad \check R_0\cdot\check G=e .
\]
Hence $R_0$ meets $O$ in $S_0\setminus\Phi_\infty$ exactly in $s_0$, with multiplicity $e$ there.
For the normalization, we compute the coefficients of $\check\Theta_1'$, $\check\Theta_1''$ and $\check\Theta_0$
in the expression of $K_{\tX''}$ in (5). As $\check\Sigma_1^2=-1$ by \ref{N3}, the equation
$K_{\tX''}\cdot\check\Sigma_1=-1$ says that $(d_D+1)$ plus the coefficient of $\check\Theta_1'$ is $-1$, so
this coefficient is $-(d_D+2)$. The equations $K_{\tX''}\cdot\check\Theta_1'=0$ and
$K_{\tX''}\cdot\check\Theta_1''=0$ then give the coefficients $2\cdot(-(d_D+2))+(d_D+1)=-(d_D+3)$ of
$\check\Theta_1''$ and $2\cdot(-(d_D+3))+(d_D+2)=-(d_D+4)$ of $\check\Theta_0$. Now,
$K_{\tX''}\cdot\check R_0=\check G\cdot\check R_0-\check\Phi\cdot\check R_0=e-3d_2$, and on the other hand
$K_{\tX''}\cdot\check R_0=\check R_0^2-(d_D+4)d_2$. Therefore
\begin{equation}\label{eq:Rsquare}
  \check R_0^2=e-3d_2+(d_D+4)d_2=e+(d_D+1)d_2=12e^2+8e+1,
\end{equation}
and the arithmetic genus $1+\tfrac12\bigl(\check R_0^2+K_{\tX''}\cdot\check R_0\bigr)$ of $\check R_0$
\cite[Chapter~V, Exercise~1.3]{Hartshorne1977} is $6e^2$.
By \ref{N4} and the paragraph after \cref{def:type}, the multiplicity sequence of $\check R_0$ at $\check r_0$ is
$d_2,e,e,e,1,\dots,1$. So the $\delta$-invariant of $\check R_0$ at $\check r_0$ is
\[
  \tfrac12d_2(d_2-1)+3\cdot\tfrac12e(e-1)=6e^2
\]
\cite[Chapter~V, Example~3.9.3]{Hartshorne1977}. As the arithmetic genus of $\check R_0$ is the genus of the
normalization of $\check R_0$ plus the sum of the $\delta$-invariants of its singular points
\cite[Chapter~IV, Exercise~1.8]{Hartshorne1977}, the normalization of $\check R_0$ has genus $0$ and
$\check R_0$ is smooth outside $\check r_0$. So the normalization of $R_0=\pi(\check R_0)$ is $\PP^1$.
\end{proof}
\section{The plane model and the normal form of the critical curve}\label{sec:plane}

In this section, $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfies $(\mathrm{Cf}_e)$ of
\cref{def:C}. We write $R_0$ for its critical curve and, as in \ref{C5}, also for the closure of $R_0$
in $S_0$. We contract
$S_0$ to the projective plane and write $t$ as a cubic polynomial. In coordinates on the
blow-up of $S_0$ at $s_0$, the critical curve is then the graph of a polynomial of degree $e$.

\subsection{The plane model}

We compute the orders of the poles of $h$ along the components of $\Phi_\infty$ and use them to
contract $S_0$ to the projective plane.

\begin{lemma}\label{lem:orders-plane}
The function $h$ has a pole of order exactly $d_D+1$ along $\Theta_0$. Moreover,
$R_0\cdot\Sigma_1=R_0\cdot\Sigma_2=0$ and $R_0\cdot O=e$.
\end{lemma}

\begin{proof}
Let $o(\,\cdot\,)$ be the order of the pole of $h$ along a curve of $S_0$. By \eqref{eq:divh},
$o(\Sigma_1)=o(\Sigma_2)=d_D+1$ and $o(O)=e+1$, and on $S_0$
\[
  \operatorname{div}(h)=R_0-o(\Sigma_1)\,\Sigma_1-o(\Sigma_2)\,\Sigma_2-o(O)\,O-\sum_\Theta o(\Theta)\,\Theta\sim0 ,
\]
where $\Theta$ runs over the components of $\Phi_\infty$.
We intersect this divisor with curves, using that a section has self-intersection $-1$
\textup{(}\cref{lem:S0}\ref{lem:S0:b}\textup{)} and the components of $\Phi_\infty$ have
self-intersection $-2$. By \ref{C5}, $R_0$ does not meet the components of the arms. By
\ref{C4} and \ref{C5}, $R_0\cdot\Sigma_1=0$. Among the sections and the components of $\Phi_\infty$, the
section $\Sigma_1$ meets only $\Theta_1'$, once. So the intersection number with $\Sigma_1$ gives
$0=0+o(\Sigma_1)-o(\Theta_1')$, and $o(\Theta_1')=d_D+1$. Let $\Sigma$ be the section through $\Theta_i'$.
The intersection numbers with $\Theta_i'$ and with $\Theta_i''$ give
\[
  o(\Theta_i'')=2o(\Theta_i')-o(\Sigma),\qquad o(\Theta_0)=2o(\Theta_i'')-o(\Theta_i') ,
\]
so that $o(\Theta_1'')=d_D+1$ and $o(\Theta_0)=d_D+1$, and, for every $i$,
$o(\Theta_i')=\bigl(o(\Theta_0)+2o(\Sigma)\bigr)/3$. Hence $o(\Theta_2')=d_D+1$ and
$o(\Theta_3')=2e+1$. The intersection numbers with $\Sigma_2$ and with $O$ give
$R_0\cdot\Sigma_2=o(\Theta_2')-o(\Sigma_2)=0$ and $R_0\cdot O=o(\Theta_3')-o(O)=e$.
\end{proof}

\begin{proposition}[The plane model]\label{prop:plane}
Let $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfy $(\mathrm{Cf}_e)$ of \cref{def:C}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:plane:a} The nine curves $\Sigma_1$, $\Sigma_2$, $O$, $\Theta_i'$, $\Theta_i''$
\textup{(}$i=1,2,3$\textup{)} can be contracted, for each $i$ in the order section, $\Theta_i'$,
$\Theta_i''$. The resulting surface is the projective plane, the image of $\Theta_0$ is a line
$\Gamma_\infty$, and the three arms are contracted to three distinct points $r_1$, $r_2$, $r_3$ of
$\Gamma_\infty$. Hence
\[
  \mathbb A=S_0\setminus(\Phi_\infty\cup\Sigma_1\cup\Sigma_2\cup O)
\]
is isomorphic to $\PP^2\setminus\Gamma_\infty\cong\C^2$. A regular function on $\mathbb A$ is a
polynomial in affine coordinates of $\mathbb A$, and its degree is the order of its pole along
$\Theta_0$.
\item\label{prop:plane:b} After subtracting a constant from $t$, there are affine
coordinates $(\zeta_1,\zeta_2)$ of $\mathbb A$ and $\lambda,q_1,q_2\in\C$ such that
\begin{equation}\label{eq:t}
  t=\tfrac12\,\zeta_1\zeta_2(\zeta_1-\zeta_2)-\lambda\,\zeta_1\zeta_2-\tfrac12\,q_1\zeta_1
  +\tfrac12\,q_2\zeta_2 ,
\end{equation}
and such that $r_1$, $r_2$, $r_3$ are the points at infinity of the lines $\{\zeta_2=0\}$,
$\{\zeta_1=0\}$, $\{\zeta_1=\zeta_2\}$.
\item\label{prop:plane:c} The form $d\zeta_1\wedge d\zeta_2$ has no zeros on
$S_0\setminus\Phi_\infty$, so $\omega$ is a constant multiple of it.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{prop:plane:a} By \ref{C1} and \ref{C2}, the sections $\Sigma_1$, $\Sigma_2$, $O$ are pairwise disjoint
$(-1)$-curves \textup{(}\cref{lem:S0}\ref{lem:S0:b}\textup{)}
that meet $\Theta_1'$, $\Theta_2'$, $\Theta_3'$, so they can be
contracted by Castelnuovo's criterion \cite[Chapter~V, Theorem~5.7]{Hartshorne1977}. For each
$i$, after the section through $\Theta_i'$ is contracted, $\Theta_i'$ has self-intersection $-1$.
After $\Theta_i'$ is contracted, so has $\Theta_i''$. After the nine contractions, the image
$\Gamma_\infty$ of $\Theta_0$ has self-intersection $-2+3=1$.
The surface is smooth and rational with Picard number $10-9=1$
\textup{(}\cref{lem:S0}\ref{lem:S0:a}\textup{)}. By the facts recalled in the proof of
\cref{lem:S0}\ref{lem:S0:a}, it is obtained from $\PP^2$ or from a surface of Picard number $2$ by
blow-ups, each of which raises the Picard number by $1$. Hence it is $\PP^2$, and $\Gamma_\infty$
is a line, because its self-intersection is $1$. The arms are attached
at three distinct points of $\Theta_0$, so $r_1$, $r_2$, $r_3$ are distinct. The contraction is
an isomorphism outside the nine curves, and the image of
$\Phi_\infty\cup\Sigma_1\cup\Sigma_2\cup O$ is $\Gamma_\infty$. So
$\mathbb A\cong\PP^2\setminus\Gamma_\infty\cong\C^2$. The degree of a polynomial on $\mathbb A$ is
the order of its pole along $\Gamma_\infty$, and this order does not change under the contraction,
which is an isomorphism near the general point of $\Theta_0$.

\ref{prop:plane:b} The function $t$ is regular on $\mathbb A$, and the coefficient of $\Theta_0$
in its polar divisor $\Phi_\infty$ is $3$, so $t$ is a polynomial of degree $3$ on $\mathbb A$.
A \emph{form} is a homogeneous polynomial in the affine coordinates in use, and the \emph{leading
form} of a polynomial is its homogeneous part of the highest degree. Let $t_3$ be the leading form
of $t$. A fiber of $t$ over a finite value does not meet $\Phi_\infty$ and
meets each of the sections $\Sigma_1$, $\Sigma_2$, $O$. So the closure in $\PP^2$ of its image
meets $\Gamma_\infty$ exactly in the points $r_1$, $r_2$, $r_3$. Hence the three linear factors of
$t_3$ are pairwise non-proportional and correspond to $r_1$, $r_2$, $r_3$. A linear change of the
affine coordinates maps three distinct points of $\Gamma_\infty$ to the points at infinity of
$\{\zeta_2=0\}$, $\{\zeta_1=0\}$, $\{\zeta_1=\zeta_2\}$, and after a multiplication of the
coordinates by a constant, $t_3=\frac12\zeta_1\zeta_2(\zeta_1-\zeta_2)$. A translation adds to the
part of degree $2$ of $t$ the derivative of $t_3$ in the direction of the translation vector, a
linear combination of $\partial_{\zeta_1}t_3=\zeta_1\zeta_2-\frac12\zeta_2^2$ and
$\partial_{\zeta_2}t_3=\frac12\zeta_1^2-\zeta_1\zeta_2$ with the coordinates of the vector as
coefficients. As $\zeta_2^2$ occurs only in the first and $\zeta_1^2$ only in the second, there is
exactly one translation after which this part is a multiple $-\lambda\,\zeta_1\zeta_2$ of
$\zeta_1\zeta_2$. We write $-\frac12q_1\zeta_1+\frac12q_2\zeta_2$
for the part of degree $1$ and subtract the constant term from $t$.

\ref{prop:plane:c} On $\PP^2$, the form $d\zeta_1\wedge d\zeta_2$ has no zeros and a pole of order
$3$ along $\Gamma_\infty$. If a point that lies on exactly one component of the divisor of a
$2$-form is blown up, the order of the form along the exceptional curve is its order along that
component plus $1$. The contraction of \ref{prop:plane:a} is the composition, for each $i$, of
the blow-up of $r_i$ \textup{(}exceptional curve $\Theta_i''$\textup{)}, of a point of
$\Theta_i''$ outside $\Theta_0$ \textup{(}exceptional curve $\Theta_i'$\textup{)} and of a point
of $\Theta_i'$ outside $\Theta_i''$ \textup{(}exceptional curve the section\textup{)}. So the
orders of $d\zeta_1\wedge d\zeta_2$ along $\Theta_i''$, $\Theta_i'$ and the sections are $-2$,
$-1$ and $0$, and its divisor on $S_0$ is $-\Phi_\infty$.
\end{proof}

We write $J_{(\zeta_1,\zeta_2)}$ for the Jacobian determinant of two functions with respect to
$(\zeta_1,\zeta_2)$, for example
\[
  J_{(\zeta_1,\zeta_2)}(g,t)=g_{\zeta_1}t_{\zeta_2}-g_{\zeta_2}t_{\zeta_1} ,
\]
and $J_{(\alpha,\rho)}$ for that with respect to the affine coordinates $(\alpha,\rho)$ of
\cref{sec:coords}.
Subtracting a constant from $t$ changes neither the conditions $(\mathrm{Cf}_e)$ nor $h$, and
$\omega$ is a constant multiple of $d\zeta_1\wedge d\zeta_2$
\textup{(}\cref{prop:plane}\ref{prop:plane:c}\textup{)}. Hence we may fix the following choices.

\begin{definition}[The choice of $t$ and $\omega$]\label{def:normalisation}
We choose $t$ as in \cref{prop:plane}\ref{prop:plane:b} and put
\[
  \omega=-d\zeta_1\wedge d\zeta_2 ,\qquad\text{so that}\qquad
  h=-J_{(\zeta_1,\zeta_2)}(g,t)\quad\text{on }\mathbb A .
\]
\end{definition}

\begin{lemma}\label{lem:poly}
Let $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfy $(\mathrm{Cf}_e)$, with $t$ and $\omega$ chosen as in \cref{def:normalisation}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:poly:a} The functions $g$ and $h$ are polynomials in $(\zeta_1,\zeta_2)$. The
polynomial $h$ is irreducible of degree $d_D+1$, and its zero set in $\mathbb A$ is
$R_0\cap\mathbb A$.
\item\label{lem:poly:b} After subtracting from $g$ a polynomial in $t$, which changes neither
$h$ nor the conditions, $g$ has degree $d_D$. With $g_{d_D}$ and $t_3$ the leading forms of $g$
and $t$, the leading form of $-h$ is $J_{(\zeta_1,\zeta_2)}(g_{d_D},t_3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:poly:a} By \ref{C3}, $g$ is regular on $\mathbb A$. As
$dg\wedge dt=J_{(\zeta_1,\zeta_2)}(g,t)\,d\zeta_1\wedge d\zeta_2$, the function $h$ is regular on
$\mathbb A$. Its degree is the order of its pole along $\Theta_0$, which is $d_D+1$ by
\cref{lem:orders-plane}. By \ref{C4}, its divisor of zeros on $\mathbb A$ is the reduced
irreducible curve $R_0\cap\mathbb A$, so $h$ is irreducible.

\ref{lem:poly:b} Let $k$ be the degree of $g$ and $g_k$ its leading form. The Jacobian
determinant $J_{(\zeta_1,\zeta_2)}$ of two forms of degrees $k$ and $k'$ is a form of degree
$k+k'-2$.
Suppose that $J_{(\zeta_1,\zeta_2)}(g_k,t_3)=0$. Then $dg_k$ and $dt_3$ are proportional, so
$d(g_k^3/t_3^k)$, a multiple of $3t_3\,dg_k-kg_k\,dt_3$, is a rational multiple of $dt_3$. By
Euler's relation, it vanishes on the vector field $\zeta_1\partial_{\zeta_1}+\zeta_2\partial_{\zeta_2}$,
on which $dt_3$ takes the value $3t_3\ne0$. Hence $d(g_k^3/t_3^k)=0$, and $g_k^3$ is a non-zero
constant multiple of $t_3^k$. As $t_3$ is a product of three pairwise non-proportional linear forms, unique
factorization shows that each of them divides $g_k$ exactly $k/3$ times. Hence $3$ divides $k$ and
$g_k$ is a constant multiple of $t_3^{k/3}$. Replacing $g$ by $g$ minus the same multiple of $t^{k/3}$ lowers the degree and does not change
$J_{(\zeta_1,\zeta_2)}(g,t)$. The poles of $g$ on $S_0\setminus\Phi_\infty$ do not change either,
because $t$ is regular there. As $h\ne0$, this stops after finitely many steps at a polynomial $g$
with $J_{(\zeta_1,\zeta_2)}(g_k,t_3)\ne0$. Then the leading form of
$-h=J_{(\zeta_1,\zeta_2)}(g,t)$ \textup{(}\cref{def:normalisation}\textup{)} is $J_{(\zeta_1,\zeta_2)}(g_k,t_3)$, of degree $k+1$, and $k=d_D$
by \ref{lem:poly:a}.
\end{proof}

From now on, $g$ is chosen as in \cref{lem:poly}\ref{lem:poly:b}.

\subsection{Coordinates adapted to the point $r_0$}\label{sec:coords}

Let $\alpha_0=(\zeta_1+\zeta_2)/2$, $\rho_0=(\zeta_1-\zeta_2)/2$ and $\varsigma=1/\rho_0$. The
rational function $\alpha_0\varsigma=\alpha_0/\rho_0$ restricts to a coordinate of the line $\Gamma_\infty$,
with the values $1$, $-1$, $\infty$ at $r_1$, $r_2$, $r_3$. The point $r_0$ of \ref{C5} lies on no
arm, so the contraction of \cref{prop:plane}\ref{prop:plane:a} is an isomorphism near $r_0$. We write $r_0$ also for its image,
a point of $\Gamma_\infty$ different from $r_1$, $r_2$, $r_3$, and put
\[
  y_0=(\alpha_0\varsigma)(r_0)\in\C\setminus\{1,-1\} .
\]
The functions $(\alpha_0\varsigma-y_0,\varsigma)$ are local coordinates of $\PP^2$ at $r_0$, and
$\Gamma_\infty=\{\varsigma=0\}$.

By \ref{C5}, the germ of $R_0$ at $r_0$ has multiplicity $d_2$ and intersection number $d_2$
with $\Gamma_\infty$. So $\varsigma$ vanishes to order $d_2$ on this germ. As the germ is of
type $(d_2,d_D+1)$, there is a local parameter $\tau$ of the germ with $\varsigma=\tau^{d_2}$ and
$\alpha_0\varsigma-y_0=\sum_{i\ge d_2}a_i\tau^i$, in which $d_D+1$ is the least $i$ with $a_i\ne0$ and
$d_2\nmid i$
\textup{(}\cref{def:type}\textup{)}. The integers $i$ with $d_2<i<d_D+1$ are not divisible by $d_2$,
because $d_D+1<2d_2$. Hence $a_i=0$ for $d_2<i<d_D+1$, and $a_{d_D+1}\ne0$. Let
\begin{equation}\label{eq:coords}
  c_1=a_{d_2}+\lambda y_0,\qquad \rho=\rho_0-\lambda,\qquad \alpha=\alpha_0-y_0\rho-c_1 ,
\end{equation}
so that $\zeta_1=\alpha+y_0\rho+c_1+\rho+\lambda$ and $\zeta_2=\alpha+y_0\rho+c_1-\rho-\lambda$. Thus
$(\alpha,\rho)$ are affine coordinates of $\mathbb A$. Let $\Gamma_0=\{\alpha=0\}\subset\mathbb A$,
$s=q_1+q_2$, and
\[
  \phi_0(\rho)=\rho(y_0\rho+c_1)^2+\tfrac12(q_2-q_1)(y_0\rho+c_1)-\rho(\rho+\lambda)^2
  -\tfrac s2(\rho+\lambda) .
\]

\begin{lemma}\label{lem:branch}
Let $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfy $(\mathrm{Cf}_e)$, with $t$, $\omega$ and $g$ chosen as in \cref{def:normalisation} and \cref{lem:poly}\ref{lem:poly:b}, and let $(\alpha,\rho)$, $\Gamma_0$ and $\phi_0$ be as in \cref{sec:coords}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:branch:a}
$t=\rho\,\alpha^2+\alpha\,\bigl(2y_0\rho^2+2c_1\rho+\tfrac12(q_2-q_1)\bigr)+\phi_0(\rho)$. Its leading
form is $t_3=\rho\bigl((\alpha+y_0\rho)^2-\rho^2\bigr)$.
\item\label{lem:branch:b} $J_{(\zeta_1,\zeta_2)}=-\frac12J_{(\alpha,\rho)}$, hence
$h=\frac12J_{(\alpha,\rho)}(g,t)$.
\item\label{lem:branch:c} On the germ of $R_0$ at $r_0$, the function $\alpha$ has a zero of order
$e$ and $\rho$ a pole of order $d_2$.
\item\label{lem:branch:d} The line $\Gamma_0$ does not meet $R_0$ in $\mathbb A$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:branch:a} Substitute $\zeta_1=\alpha_0+\rho+\lambda$ and $\zeta_2=\alpha_0-\rho-\lambda$ in
\eqref{eq:t}. Then $\zeta_1\zeta_2=\alpha_0^2-(\rho+\lambda)^2$ and $\zeta_1-\zeta_2=2(\rho+\lambda)$, so
$\frac12\zeta_1\zeta_2(\zeta_1-\zeta_2)-\lambda\zeta_1\zeta_2
=\rho\bigl(\alpha_0^2-(\rho+\lambda)^2\bigr)$, and
$-\frac12q_1\zeta_1+\frac12q_2\zeta_2=\frac12(q_2-q_1)\alpha_0-\frac s2(\rho+\lambda)$. Now put
$\alpha_0=\alpha+y_0\rho+c_1$ and collect the powers of $\alpha$.

\ref{lem:branch:b}
$d\alpha\wedge d\rho=d\alpha_0\wedge d\rho_0=\frac14(d\zeta_1+d\zeta_2)\wedge(d\zeta_1-d\zeta_2)
=-\frac12\,d\zeta_1\wedge d\zeta_2$.

\ref{lem:branch:c} We have $\alpha=\rho_0(\alpha_0\varsigma-y_0)-(c_1-\lambda y_0)$, hence
$\alpha\varsigma=(\alpha_0\varsigma-y_0)-a_{d_2}\varsigma$, which vanishes to order exactly $d_D+1$ on this germ, by
the choice of $c_1$. As $\varsigma$ vanishes to order $d_2$, the function $\alpha$ vanishes to
order $d_D+1-d_2=e$, and $\rho=1/\varsigma-\lambda$ has a pole of order $d_2$.

\ref{lem:branch:d} The function $\alpha\varsigma$ is a local equation at $r_0$ of the closure of
$\Gamma_0$. By \ref{lem:branch:c}, the intersection number at $r_0$ of this line with the closure of
$R_0\cap\mathbb A$ is $d_D+1$. This closure is a curve of degree $d_D+1$
\textup{(}\cref{lem:poly}\ref{lem:poly:a}\textup{)}, so by B\'ezout's theorem
\cite[Chapter~I, Corollary~7.8]{Hartshorne1977} there is no other
intersection point.
\end{proof}

\subsection{The blow-up of $s_0$ and the normal form}\label{sec:blowup}

Let $s_0$ be the point of \ref{C6}. We put
\begin{equation}\label{eq:mu}
\begin{gathered}
  \mu_3=\tfrac12(q_1-q_2),\qquad \mu_2=t(s_0)-2c_1\mu_3-\phi_0(0),\\
  \vartheta=\frac1\alpha,\qquad \beta=\alpha^3\rho-\mu_3\alpha^2-\mu_2\alpha .
\end{gathered}
\end{equation}
Let $S_0'\to S_0$ be the blow-up of $s_0$, with exceptional curve $G$, and let $U$ be the
complement in $S_0'$ of $\Phi_\infty$ and of the proper transforms of $\Sigma_1$, $\Sigma_2$ and
$O$. Let $G^\circ$ be $G$ without its point on the proper transform of $O$. Then
$U=\mathbb A\sqcup G^\circ$.

\begin{lemma}\label{lem:T}
With the hypotheses and the notation of \cref{lem:branch}, let $\vartheta$ and $\beta$ be as in \eqref{eq:mu}, and $U$ and $G^\circ$ as in \cref{sec:blowup}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:T:a} $\rho=\vartheta^3\beta+\mu_2\vartheta^2+\mu_3\vartheta$. Hence every
polynomial in $(\alpha,\rho)$ is a polynomial in $\vartheta$, $\vartheta^{-1}$ and $\beta$.
\item\label{lem:T:b} The pair $(\vartheta,\beta)$ is an isomorphism from $U\setminus\Gamma_0$ onto
$\C^2$ that maps $G^\circ$ onto $\{\vartheta=0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The pair $(\vartheta,\beta)$ is obtained by following in charts the three blow-ups over $r_3$ that
the contraction of \cref{prop:plane}\ref{prop:plane:a} undoes, and then the blow-up of $s_0$.

\ref{lem:T:a} is the definition of $\beta$, solved for $\rho$.

\ref{lem:T:b} Let $\beta_1=\rho$, $\beta_2=\alpha\beta_1$
and $\beta_3=\alpha(\beta_2-\mu_3)$, so that $\beta=\alpha(\beta_3-\mu_2)$. By
\cref{lem:branch}\ref{lem:branch:a} and $\frac12(q_2-q_1)=-\mu_3$,
\[
  t=\beta_3+2c_1\beta_2+2y_0\beta_1\beta_2+\phi_0(\beta_1) .
\]
The complement of the closure of $\Gamma_0$ in $\PP^2$ is an affine plane with the coordinates
$(\vartheta,\rho\vartheta)$, in which $\Gamma_\infty=\{\vartheta=0\}$. Its origin is $r_3$, because
$r_3$ is the point at infinity of the line $\{\zeta_1=\zeta_2\}$
\textup{(}\cref{prop:plane}\ref{prop:plane:b}\textup{)}, on which $\rho=-\lambda$ is constant and
$\alpha$ is not, so that $\rho\vartheta=\rho/\alpha$ vanishes at $r_3$. Of the three blow-ups over $r_3$, the
center of the second
is the point of $\Theta_3''\setminus\Theta_0$ through which the proper transforms of the fibers of
$t$ pass. The center of the third is the point of $\Theta_3'\setminus\Theta_3''$ with the same
property, because the fibers meet $O$. The blow-up of the origin has the chart
$(\vartheta,\beta_1)$, in which the exceptional curve is $\{\vartheta=0\}$ without its point on the
proper transform of $\Gamma_\infty$. In this chart,
$\vartheta^2t=\beta_1-\mu_3\vartheta+\vartheta\,(2y_0\beta_1^2+2c_1\beta_1)+\vartheta^2\phi_0(\beta_1)$, so the
proper transforms of the fibers pass through the origin. The blow-up of the origin of the chart
$(\vartheta,\beta_1)$ has the chart $(\vartheta,\beta_2)$, in which
$t=\vartheta^{-1}(\beta_2-\mu_3)+2c_1\beta_2+2y_0\vartheta\beta_2^2+\phi_0(\vartheta\beta_2)$, so the proper
transforms of the fibers pass through the point $(0,\mu_3)$ of the exceptional curve. The blow-up
of this point has the chart $(\vartheta,\beta_3)$, in which $t$ is a polynomial, and
\[
  t=\beta_3+2c_1\mu_3+\phi_0(0)\qquad\text{on }\{\vartheta=0\} .
\]
So $(\vartheta,\beta_3)$ is an isomorphism from $(\mathbb A\setminus\Gamma_0)\cup(O\setminus\Phi_\infty)$
onto $\C^2$ that maps $O\setminus\Phi_\infty$ onto $\{\vartheta=0\}$, and $s_0$, the point of $O$
at which $t$ takes the value $t(s_0)$, is the point $(0,\mu_2)$. The blow-up of $s_0$ has the chart $(\vartheta,\beta)$ with
$\beta_3-\mu_2=\vartheta\beta$, which contains the exceptional curve $G$ without its point on the
proper transform of $O=\{\vartheta=0\}$.
\end{proof}

\begin{proposition}[The normal form]\label{prop:normal}
Let $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfy $(\mathrm{Cf}_e)$ of \cref{def:C}, with $h$ as in
\ref{C4}, the coordinates $(\alpha,\rho)$ of \eqref{eq:coords} and $\mu_2$, $\mu_3$ of
\eqref{eq:mu}. There are a monic polynomial $\psi$ of degree $e$ and non-zero constants $\varepsilon$, $c_0$
such that, in $\C[\alpha,\rho]$,
\begin{equation}\label{eq:normal}
  h=\varepsilon\,\Psi,\qquad \Psi=\alpha\,\psi(\beta)-c_0 ,\qquad
  \beta=\alpha^3\rho-\mu_3\alpha^2-\mu_2\alpha .
\end{equation}
\end{proposition}

\begin{proof}
In the plane $U\setminus\Gamma_0\cong\C^2$ with the coordinates $(\vartheta,\beta)$, the proper
transform of the critical curve is a rational curve with one place at infinity, on which $\beta$
has degree $1$ and $\vartheta$ degree $e$. So it is the graph of a polynomial of degree $e$ in
$\beta$, and its equation, multiplied by $\alpha$, has the same zero set as $h$.

Let $R_0'$ be the proper transform in $S_0'$ of $R_0$. By \cref{lem:orders-plane},
$R_0\cdot O=e$ and $R_0\cdot\Sigma_1=R_0\cdot\Sigma_2=0$. By \ref{C6}, $R_0$ meets
$O$ only at $s_0$, with multiplicity $e$. Hence $R_0'$ does not meet the proper transform of $O$. By
\ref{C5}, $R_0$ meets $\Phi_\infty$ only at $r_0$ and is unibranch there. Hence
$R_0'\cap U=R_0'\setminus\{r_0\}$, and by \ref{C6} its normalization is the affine line. A regular function on $U$ restricts on $R_0'\cap U$ to a
polynomial in a coordinate of this line, whose degree is the order of its pole on the germ at $r_0$.
\begin{itemize}
\item The function $\vartheta=1/\alpha$ is regular on $R_0'\cap U$. In $\mathbb A$, this is
\cref{lem:branch}\ref{lem:branch:d}, and near $G^\circ$ it is a coordinate
\textup{(}\cref{lem:T}\ref{lem:T:b}\textup{)}. By \cref{lem:branch}\ref{lem:branch:c}, its
restriction is a polynomial of degree $e$.
\item The functions $\rho$ and $\beta$ are regular on $U\setminus\Gamma_0$, which contains
$R_0'\cap U$ \textup{(}\cref{lem:T}\textup{)}. The restriction of $\rho$ has degree $d_2$, by
\cref{lem:branch}\ref{lem:branch:c}.
\item In $\rho=\vartheta^3\beta+\mu_2\vartheta^2+\mu_3\vartheta$, the last two terms have degree at
most $2e<d_2$ on $R_0'\cap U$. Hence the restriction of $\beta$ has degree $d_2-3e=1$.
\end{itemize}
So $\beta$ is a coordinate on the normalization of $R_0'\cap U$, and $\vartheta=\chi(\beta)$
on $R_0'\cap U$ with a polynomial $\chi$ of degree $e$. The curve $R_0'\cap U$ and the graph
$\{\vartheta=\chi(\beta)\}$ are irreducible closed curves of $U\setminus\Gamma_0\cong\C^2$,
and one contains the other. Hence they are equal. Write $\chi=\psi/c_0$ with $\psi$ monic
and $c_0\ne0$, and $\Psi=\alpha\psi(\beta)-c_0\in\C[\alpha,\rho]$. On $\mathbb A\setminus\Gamma_0$,
where $\alpha$ has no zeros, $\Psi=c_0\,\alpha\,\bigl(\chi(\beta)-\vartheta\bigr)$. The
function $\vartheta-\chi(\beta)$ vanishes to order $1$ along its zero set, because
$\bigl(\vartheta-\chi(\beta),\beta\bigr)$ are coordinates of $U\setminus\Gamma_0\cong\C^2$. On
$\Gamma_0$, we have $\beta=0$ and $\Psi=-c_0\ne0$. So the divisor of zeros of $\Psi$ on $\mathbb A$
is the reduced curve $R_0\cap\mathbb A$. By \cref{lem:poly}\ref{lem:poly:a}, $h$ is irreducible
with the same zero set. Hence $h=\varepsilon\,\Psi$ with a non-zero constant $\varepsilon$.
\end{proof}

The polynomial $\beta$ has the leading form $\alpha^3\rho$ of degree $4$, and $\psi$ is monic of degree
$e$. Hence the leading form of $\Psi=\alpha\psi(\beta)-c_0$ is $\alpha\,(\alpha^3\rho)^e=\alpha^{d_2}\rho^e$, of
degree $d_D+1$. By \cref{lem:branch}\ref{lem:branch:b} and \cref{lem:poly}\ref{lem:poly:b},
\begin{equation}\label{eq:J}
  J_{(\alpha,\rho)}(g,t)=2\varepsilon\,\Psi,\qquad
  J_{(\alpha,\rho)}(g_{d_D},t_3)=2\varepsilon\,\alpha^{d_2}\rho^e .
\end{equation}
The equation $J_{(\alpha,\rho)}(g,t)=2\varepsilon\,\Psi$ is the Jacobian equation of the introduction in
the coordinates $(\alpha,\rho)$.

\begin{remark}[Comparison with \cite{GGV}]\label{rem:ggv}
For $e=1$, the polynomial $\psi$ is $\beta+\psi(0)$, and \eqref{eq:J} reads
$J_{(\alpha,\rho)}(g,t)=2\varepsilon(\alpha^4\rho-\mu_3\alpha^3-\mu_2\alpha^2+\psi(0)\,\alpha-c_0)$ with
$c_0\ne0$. Guccione, Guccione and Valqui reduce
the degrees $(64,48)$ to a pair $(P_6,Q_6)$ of degrees $4$ and $3$ with, in their notation,
$[P_6,Q_6]=x^4y+\mu_3x^3+\mu_2x^2+\mu_1x+\mu_0$ and $\mu_0\ne0$, the case $j=1$ of
\cite[Theorem~8.12]{GGV}.
\end{remark}
\section{Parity and residues}\label{sec:parity}

In this section, $e$ is a positive integer not divisible by $3$, $d_2=3e+1$ and $d_D=4e$
\textup{(}as in \cref{def:type}\textup{)}, and
$(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfies $(\mathrm{Cf}_e)$. The functions $t$ and
$g$ are chosen as in \cref{sec:plane}, and we use the coordinates $(\alpha,\rho)$, the
constants $y_0$, $c_1$, $\lambda$, $q_1$, $q_2$, $s$, $\mu_2$, $\mu_3$ and the normal form
\eqref{eq:normal} of \cref{prop:normal}. We write $J=J_{(\alpha,\rho)}$ for the Jacobian determinant of
\cref{sec:plane}. As there, a form is a homogeneous polynomial, here in $(\alpha,\rho)$. The Jacobian
determinant of two forms of degrees $k$ and $k'$ is a form of degree $k+k'-2$.

\emph{The equation in the coordinates $(\alpha,\rho)$.} By \cref{lem:branch}\ref{lem:branch:a}, the relation
$\mu_3=\frac12(q_1-q_2)$ of \eqref{eq:mu} and \eqref{eq:J},
\begin{equation}\label{eq:standard}
\begin{gathered}
  t=\rho\,\alpha^2+\alpha\,\bigl(2y_0\rho^2+2c_1\rho-\mu_3\bigr)+\phi_0(\rho),\\
  \phi_0(\rho)=\rho\,(y_0\rho+c_1)^2-\mu_3\,(y_0\rho+c_1)-\rho\,(\rho+\lambda)^2
  -\tfrac s2(\rho+\lambda),\\
  J(g,t)=2\varepsilon\Psi,\qquad \Psi=\alpha\,\psi(\beta)-c_0,\qquad
  \beta=\alpha^3\rho-\mu_3\alpha^2-\mu_2\alpha .
\end{gathered}
\end{equation}
The leading form of $t$ is $t_3=\rho\bigl((\alpha+y_0\rho)^2-\rho^2\bigr)=\rho^3(y^2-1)$ with
$y=\alpha/\rho+y_0$. On $\Gamma_\infty$, the function $y$ restricts to the same coordinate as the
function $\alpha_0/\rho_0$ of \cref{sec:coords}, so it takes the values $1$, $-1$ and $y_0$ at $r_1$,
$r_2$ and $r_0$. For $j\le e$, the polynomial $\alpha\,\beta^j$ is a linear combination of the
monomials $\alpha\,(\alpha^3\rho)^i(\mu_3\alpha^2)^{i'}(\mu_2\alpha)^{i''}$ with $i+i'+i''=j$, and the coefficient
of such a monomial is $\pm j!/(i!\,i'!\,i''!)\ne0$. Such a monomial has degree $4j+1-2i'-3i''$.
For $j<e$, this degree is at most $4e-3=d_D-3$. Hence $\Psi$ has no part of degree $d_D$, and its
part of degree $d_D-1$ comes from $j=e$, $i'=1$, $i''=0$ and is
$-e\,\mu_3\,\alpha^{d_2-1}\rho^{e-1}$.

\emph{Weights.} We give the weight $1$ to $\alpha$, $\rho$, $c_1$ and $\lambda$, the weight $2$ to
$q_1$, $q_2$, $s$ and $\mu_3$, the weight $3$ to $\mu_2$, and the weight $0$ to the number
$y_0$. Then $t$ is homogeneous of weight $3$, and $\beta$ of weight $4$. The \emph{parameters of
weight one} are $c_1$ and $\lambda$. The leading forms $t_3$ and $\alpha^{d_2}\rho^e$ of $t$ and $\Psi$
contain no parameter other than $y_0$.

We show that no tuple satisfies $(\mathrm{Cf}_e)$ for $e\equiv1\pmod3$, by comparing the parts of
\eqref{eq:J} of each parity in $\alpha$ and taking residues at $y=\pm1$.

\begin{lemma}\label{lem:operator}
Let $k\ge0$ be an integer and $j\ge0$ an even integer. There is no polynomial $\mathcal A(y)$
with $3(y^2-1)\mathcal A'-2k\,y\,\mathcal A=y^j$.
\end{lemma}

\begin{proof}
The operator $\mathcal A\mapsto3(y^2-1)\mathcal A'-2k\,y\,\mathcal A$ exchanges even and odd
polynomials, so the odd part of $\mathcal A$ alone satisfies the equation. Write
$\mathcal A=\sum a_iy^i$ with $i$ odd. The coefficient of $y^l$, $l$ even, gives
\[
  \bigl(3(l-1)-2k\bigr)a_{l-1}-3(l+1)a_{l+1}=[\,l=j\,] ,
\]
where $[\,l=j\,]$ is $1$ if $l=j$ and $0$ otherwise. If $j\ge2$, then $a_1=0$ from $l=0$, then
$a_3=\dots=a_{j-1}=0$ from $l=2,\dots,j-2$, and $a_{j+1}=-1/(3(j+1))\ne0$ from $l=j$. If $j=0$,
then $a_1=-1/3\ne0$. Beyond this, $a_{i+2}=(3i-2k)\,a_i/(3(i+2))$ for odd $i$, and $3i-2k\ne0$
because $3i$ is odd. So infinitely
many coefficients are different from $0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:bracket}
Let $y=\alpha/\rho+y_0$, so that $t_3=\rho^3(y^2-1)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:bracket:a} For a polynomial $\mathcal A$ and an integer $k\ge\deg\mathcal A$,
\[
  J\bigl(\rho^k\mathcal A(y),t_3\bigr)=\rho^{k+1}\bigl(3(y^2-1)\mathcal A'(y)-2k\,y\,\mathcal A(y)\bigr) .
\]
\item\label{lem:bracket:b} If $G$ is a form of degree $k$ with $J(G,t_3)=0$, then
$G$ is a constant multiple of $t_3^{k/3}$. In particular, $G=0$ if $3\nmid k$, and also if
$y_0=0$ and $G$ is odd in $\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:bracket:a} is a direct computation with
$\partial_\alpha(\rho^k\mathcal A)=\rho^{k-1}\mathcal A'$ and
$\partial_\rho(\rho^k\mathcal A)=\rho^{k-1}\bigl(k\mathcal A-(y-y_0)\mathcal A'\bigr)$.
\ref{lem:bracket:b} is the argument in the proof of \cref{lem:poly}\ref{lem:poly:b}. If $y_0=0$, then
$t_3=\rho(\alpha^2-\rho^2)$ is even in $\alpha$, and so are the multiples of $t_3^{k/3}$. A form that is odd and
even in $\alpha$ is $0$.
\end{proof}

\subsection{The moment functional}\label{sec:period}

For $b\in\C$ such that $2b+2$ is not an integer $\le0$, let $\mathcal L_b$ be the linear functional on
$\C[Y]$ defined by
\begin{equation}\label{eq:ell}
  \mathcal L_b(1)=1,\qquad \mathcal L_b(Y)=0,\qquad \mathcal L_b(Y^{j+1})=\frac{j}{j+2b+2}\,\mathcal L_b(Y^{j-1})\quad(j\ge1) .
\end{equation}
For $\operatorname{Re}b>-1$, $\mathcal L_b(\mathcal A)$ is the integral of $\mathcal A(Y)(1-Y^2)^b$
over $[-1,1]$ divided by the integral of $(1-Y^2)^b$, as integration by parts shows.
The recursion \eqref{eq:ell} extends it to every $b$ such that $2b+2$ is not an integer $\le0$.
As $(Y^2-1)\,jY^{j-1}+2(b+1)\,Y\cdot Y^j=(j+2b+2)Y^{j+1}-jY^{j-1}$, the functional $\mathcal L_b$
vanishes on $(Y^2-1)\mathcal A'+2(b+1)Y\mathcal A$ for every polynomial $\mathcal A$. By \eqref{eq:ell}, $\mathcal L_b(Y^j)=0$
for odd $j$ and $\mathcal L_b(Y^j)\ne0$ for even $j$. Let
\[
  \Pi_j(y;b)=\mathcal L_b\bigl((Y-y)^j\bigr) .
\]

\begin{lemma}\label{lem:period}
Let $b\in\C$ be such that $2b+2$ is not an integer $\le0$, and let $\mathcal L_b$ and $\Pi_j$ be as in \cref{sec:period}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:period:a} For $j\ge1$,
$(j+2b+2)\,\Pi_{j+1}+2y\,(j+b+1)\,\Pi_j+j\,(y^2-1)\,\Pi_{j-1}=0$, all at $(y;b)$.
\item\label{lem:period:b} If $y_0^2\ne1$ and $\Pi_j(y_0;b)=0$ for some $j\ge1$, then
$\Pi_{j-1}(y_0;b)\ne0$.
\item\label{lem:period:c} The linear functional $\mathcal L'\colon\mathcal A\mapsto\mathcal L_b\bigl((Y^2-1)\mathcal A\bigr)$ vanishes on
$(Y^2-1)\mathcal A'+2(b+2)Y\mathcal A$ for every polynomial $\mathcal A$. With $\Pi'_j(y)=\mathcal L'\bigl((Y-y)^j\bigr)$, we
have, for $j\ge2$,
\[
  (j-1)\,\Pi'_{j-2}(y)=-2(b+1)\,\bigl(\Pi_j(y;b)+y\,\Pi_{j-1}(y;b)\bigr) .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:period:a} Apply $\mathcal L_b$ to $(Y^2-1)\mathcal A'+2(b+1)Y\mathcal A$ with $\mathcal A=(Y-y)^j$, and substitute
$Y^2-1=(Y-y)^2+2y(Y-y)+(y^2-1)$ and $Y=(Y-y)+y$.

\ref{lem:period:b} If also $\Pi_{j-1}(y_0;b)=0$, then \ref{lem:period:a} gives successively
$\Pi_{j-2}(y_0;b)=\dots=\Pi_0(y_0;b)=0$, because the coefficients $j'(y_0^2-1)$ are different
from $0$. But $\Pi_0=\mathcal L_b(1)=1$.

\ref{lem:period:c} We have
$(Y^2-1)\bigl((Y^2-1)\mathcal A'+2(b+2)Y\mathcal A\bigr)=(Y^2-1)\bigl((Y^2-1)\mathcal A\bigr)'+2(b+1)Y\,(Y^2-1)\mathcal A$. For the
second statement, $\Pi'_{j-2}=\Pi_j+2y\,\Pi_{j-1}+(y^2-1)\,\Pi_{j-2}$, and \ref{lem:period:a} for
$j-1$ expresses $(j-1)(y^2-1)\Pi_{j-2}$.
\end{proof}

Let
\[
  b_0=-\frac{d_D}{3}-1=-\frac{4e}{3}-1 .
\]
Then $2b_0+2=-8e/3$ is not an integer, because $3\nmid e$. Hence $\mathcal L_{b_0}$ is defined.

\begin{lemma}[Weight zero]\label{lem:weight0}
Write the leading form of $g$ as $g_{d_D}=\rho^{d_D} \mathcal Q(y)$, with $y=\alpha/\rho+y_0$. Then
\[
  3(y^2-1)\,\mathcal Q'-2d_D\,y\,\mathcal Q=2\varepsilon\,(y-y_0)^{d_2} ,\qquad\text{and}\qquad \Pi_{d_2}(y_0;b_0)=0 .
\]
In particular, if $y_0=0$, then $d_2$ is odd, that is, $e$ is even.
\end{lemma}

\begin{proof}
The equation is \eqref{eq:J} and \cref{lem:bracket}\ref{lem:bracket:a}, because
$\alpha^{d_2}\rho^e=\rho^{d_D+1}(y-y_0)^{d_2}$. Its left-hand side is
$3\bigl((y^2-1)\mathcal Q'+2(b_0+1)\,y\,\mathcal Q\bigr)$, on which $\mathcal L_{b_0}$ vanishes. Hence
$2\varepsilon\,\Pi_{d_2}(y_0;b_0)=0$. If $y_0=0$, then $\Pi_{d_2}(0;b_0)=\mathcal L_{b_0}(Y^{d_2})$, which is
different from $0$ for even $d_2$.
\end{proof}

\subsection{\texorpdfstring{The root $y_0=0$ of $\Pi_{d_2}(y;b_0)$}{The root y\_0 = 0}}

By \cref{lem:weight0}, $y_0$ is a root of the polynomial $\Pi_{d_2}(y;b_0)$ in $y$.
We first exclude the case $y_0=0$, $c_1=0$, $q_1=q_2$.

\begin{proposition}\label{prop:symmetric}
If $(\mathrm{Cf}_e)$ holds, the case $y_0=0$, $c_1=0$, $q_1=q_2$ does not occur.
\end{proposition}

\begin{proof}
We compare the parts of \eqref{eq:J} that are even in $\alpha$. Let $y_0=c_1=0$ and $q_1=q_2$. Then
$\mu_3=0$. By \eqref{eq:standard}, $t=\rho\alpha^2+\phi_0(\rho)$ with
$\phi_0(\rho)=-\rho(\rho+\lambda)^2-\frac s2(\rho+\lambda)$. Hence $t$ is even in $\alpha$, and
$t_3=\rho\alpha^2-\rho^3$. In $J(g,t)=2\varepsilon\Psi$, we have $\beta=\alpha^3\rho-\mu_2\alpha$, which is
odd in $\alpha$. Split
$g=g^++g^-$ into its even and odd parts with respect to $\alpha$. As $t$ is even, $J(g^+,t)$ is odd
and $J(g^-,t)$ is even in $\alpha$. Let $\psi=\psi_{\mathrm{ev}}+\psi_{\mathrm{od}}$ be the
decomposition of $\psi$ into even and odd parts with respect to $\beta$. Then the even part of $\Psi$
with respect to $\alpha$ is $\alpha\psi_{\mathrm{od}}(\beta)-c_0$. Hence
\[
  J(g^-,t)=2\varepsilon\,\bigl(\alpha\,\psi_{\mathrm{od}}(\beta)-c_0\bigr) .
\]
The right-hand side is not $0$, so $g^-\ne0$. Let $k\ge1$ be the degree of $g^-$ and $G$ its
leading form. As $G$ is odd in $\alpha$, $J(G,t_3)\ne0$ by \cref{lem:bracket}\ref{lem:bracket:b},
and the leading form of the left-hand side is $J(G,t_3)$, of degree $k+1\ge2$. Then the
right-hand side has degree at least $2$, so $\psi_{\mathrm{od}}\ne0$. Let $\beta^j$ be the highest
power of $\beta$ in $\psi_{\mathrm{od}}$, with $j$ odd. Then the leading form of the right-hand
side is a non-zero multiple of $\alpha^{3j+1}\rho^j$, and $k=4j$. Writing $G=\rho^k\mathcal A(y)$, we
get from \cref{lem:bracket}\ref{lem:bracket:a} that $3(y^2-1)\mathcal A'-2k\,y\,\mathcal A$ is a
non-zero multiple of $y^{3j+1}$. As $3j+1$ is even, this contradicts \cref{lem:operator}.
\end{proof}

\begin{proposition}\label{prop:zero-root}
If $y_0=0$ and $c_1=0$, then $q_1=q_2$.
\end{proposition}

\begin{proof}
We compare, degree by degree, the parts of \eqref{eq:J} that are even in $\alpha$. For the parts of
$g$ of degrees $d_D$, $d_D-1$ and $d_D-2$, this leads to equations to which
\cref{lem:operator,lem:bracket} apply.
Let $y_0=c_1=0$. By \cref{lem:weight0}, $d_2$ is odd.
By \eqref{eq:standard}, $t=t^++t^-$, where $t^-=-\mu_3\alpha$ and $t^+$ is the polynomial $t$ of
the proof of \cref{prop:symmetric}, even in $\alpha$ with leading form $t_3=\rho\alpha^2-\rho^3$.
The parts of degree $d_D$ and $d_D-1$ of $\Psi$ are given after \eqref{eq:standard}. Split
$g=g^++g^-$ as in the proof of \cref{prop:symmetric}. The even part
of $J(g,t)$ with respect to $\alpha$ is $J(g^+,t^-)+J(g^-,t^+)$, and
$J(g^+,t^-)=-\partial_\rho g^+\cdot\partial_\alpha t^-=\mu_3\,\partial_\rho g^+$.

\emph{(1) The leading form $g_{d_D}$ of $g$ is even in $\alpha$.} By \eqref{eq:J},
$J(g_{d_D},t_3)=2\varepsilon\,\alpha^{d_2}\rho^e$, which is odd in $\alpha$ because $d_2$ is odd. The odd part
$G$ of $g_{d_D}$ satisfies $J(G,t_3)=0$ \textup{(}compare the even parts\textup{)}, so $G=0$ by
\cref{lem:bracket}\ref{lem:bracket:b}. Hence $g_{d_D}=\rho^{d_D} \mathcal Q(y)$ with an even polynomial $\mathcal Q$, and
$3(y^2-1)\mathcal Q'-2d_D\,y\,\mathcal Q=2\varepsilon\,y^{d_2}$.

\emph{(2) The part $G_1$ of degree $d_D-1$ of $g^-$ is $0$.} By (1), $g^-$ has degree at most
$d_D-1$. We compare the parts of degree $d_D$ of the even parts. As $J(g^+,t^-)$ has degree at
most $d_D-1$ and the part of degree $d_D$ of $\Psi$ is $0$, we get $J(G_1,t_3)=0$. As $G_1$ is
odd in $\alpha$, \cref{lem:bracket}\ref{lem:bracket:b} gives $G_1=0$.

\emph{(3) $\mu_3=0$.} Let $G_2=\rho^{d_D-2}\mathcal A_2(y)$ be the part of degree $d_D-2$ of
$g^-$. By (2), the part of degree $d_D-1$ of the even parts gives
\[
  \mu_3\,\partial_\rho g_{d_D}+J(G_2,t_3)=-2\varepsilon\,e\,\mu_3\,\alpha^{d_2-1}\rho^{e-1} .
\]
We have $\partial_\rho\bigl(\rho^{d_D} \mathcal Q(\alpha/\rho)\bigr)=\rho^{d_D-1}(d_D \mathcal Q-y\mathcal Q')$ and
$\alpha^{d_2-1}\rho^{e-1}=\rho^{d_D-1}y^{d_2-1}$. With
$\mathcal D(\mathcal A)=3(y^2-1)\mathcal A'-2(d_D-2)\,y\,\mathcal A$, this is
\[
  \mathcal D(\mathcal A_2)=-\mu_3\,\bigl(2\varepsilon\,e\,y^{d_2-1}+d_D \mathcal Q-y\mathcal Q'\bigr) .
\]
Differentiating the equation of $\mathcal Q$ gives
$3(y^2-1)\mathcal Q''=2d_D \mathcal Q+(2d_D-6)\,y\mathcal Q'+2\varepsilon d_2\,y^{d_2-1}$, hence
$\mathcal D(\mathcal Q')=2(d_D \mathcal Q-y\mathcal Q')+2\varepsilon d_2\,y^{d_2-1}$. So the expression in the
parentheses is $\frac12\mathcal D(\mathcal Q')+\varepsilon(2e-d_2)\,y^{d_2-1}
=\frac12\mathcal D(\mathcal Q')-\varepsilon(e+1)\,y^{d_2-1}$, and
\[
  \mathcal D\bigl(\mathcal A_2+\tfrac{\mu_3}2\,\mathcal Q'\bigr)=\varepsilon\,(e+1)\,\mu_3\,y^{d_2-1} .
\]
As $d_2-1$ is even, \cref{lem:operator} gives $\mu_3=0$, that is, $q_1=q_2$.
\end{proof}

\begin{proposition}\label{thm:nonzero}
If $(\mathrm{Cf}_e)$ holds, then $(y_0,c_1)\ne(0,0)$.
\end{proposition}

\begin{proof}
If $y_0=c_1=0$, then $q_1=q_2$ by \cref{prop:zero-root}, which contradicts
\cref{prop:symmetric}.
\end{proof}

\subsection{The parameters of weight one}

We compare the parts of even degree of \eqref{eq:J}.

\begin{proposition}\label{prop:weight-one}
If $(\mathrm{Cf}_e)$ holds, the parameters $c_1$ and $\lambda$ are not both $0$.
\end{proposition}

\begin{proof}
If $c_1=\lambda=0$, then $t$ has only terms of odd degree, and the parts of even degree of
\eqref{eq:J} lead to an equation for $y_0$ that, with \cref{lem:weight0}, forces $y_0=0$. Let
$c_1=\lambda=0$. By \eqref{eq:standard},
\[
  t=\rho\,\alpha^2+\alpha\,\bigl(2y_0\rho^2-\mu_3\bigr)+(y_0^2-1)\,\rho^3
  -\bigl(\mu_3y_0+\tfrac s2\bigr)\rho .
\]
Let
$g_{\mathrm{od}}$ be the sum of the homogeneous parts of odd degree of $g$. Then
$J(g_{\mathrm{od}},t)$ is the sum of the parts of even degree of $J(g,t)=2\varepsilon\Psi$. By the
expansion of $\alpha\,\beta^j$ after \eqref{eq:standard}, a monomial of $\alpha\,\beta^j$, $j\le e$, has
degree $4j+1-2i'-3i''$, which is even if and only if $i''$ is odd. For odd $i''$, the degree is at
most $4e-2$, with equality only for $j=e$, $i''=1$, $i'=0$. So the part of even degree of $\Psi$
consists of these monomials and of the constant $-c_0$.

Let $G$ be the leading form of $g_{\mathrm{od}}$, of odd degree $k$. As $J(g_{\mathrm{od}},t)\ne0$
\textup{(}its constant term is $-2\varepsilon c_0$\textup{)}, the reduction in the proof of
\cref{lem:poly}\ref{lem:poly:b}, applied to $g_{\mathrm{od}}$, lets us assume $J(G,t_3)\ne0$. It
keeps only terms of odd degree, because $k/3$ is odd and $t$ has only terms of odd degree. Then $J(g_{\mathrm{od}},t)$ has degree $k+1\ge2$.

We have $\mu_2\ne0$. Indeed, if $\mu_2=0$, the terms with $i''$ odd vanish and the part of even degree of
$\Psi$ is the constant $-c_0$, whereas $J(g_{\mathrm{od}},t)$ has degree at least $2$. Hence
the leading form of the part of even degree of $\Psi$ is $-e\,\mu_2\,\alpha^{d_2-2}\rho^{e-1}$, of
degree $4e-2$. So $k+1=4e-2$, that is, $k=d_D-3$, and
$J(G,t_3)=-2\varepsilon\,e\,\mu_2\,\alpha^{d_2-2}\rho^{e-1}$. Writing $G=\rho^k\mathcal A(y)$, we get
from \cref{lem:bracket}\ref{lem:bracket:a}
\[
  3(y^2-1)\mathcal A'-2(d_D-3)\,y\,\mathcal A=-2\varepsilon\,e\,\mu_2\,(y-y_0)^{d_2-2} .
\]
The left-hand side is $3\bigl((y^2-1)\mathcal A'+2(b_0+2)\,y\,\mathcal A\bigr)$, on which the
functional $\mathcal L'$ of \cref{lem:period}\ref{lem:period:c} \textup{(}with $b=b_0$\textup{)} vanishes.
Hence $\Pi'_{d_2-2}(y_0)=0$. By \cref{lem:period}\ref{lem:period:c} and $\Pi_{d_2}(y_0;b_0)=0$
\textup{(}\cref{lem:weight0}\textup{)}, $(b_0+1)\,y_0\,\Pi_{d_2-1}(y_0;b_0)=0$. By
\cref{lem:period}\ref{lem:period:b}, $\Pi_{d_2-1}(y_0;b_0)\ne0$, and $b_0+1=-4e/3\ne0$. So $y_0=0$
and $c_1=0$, which contradicts \cref{thm:nonzero}.
\end{proof}

\subsection{The residues at \texorpdfstring{$y=\pm1$}{y = 1 and y = -1}}\label{sec:residues}

The points $y=\pm1$ of $\Gamma_\infty$ are $r_1$ and $r_2$, onto which the sections $\Sigma_1$ and
$\Sigma_2$ are contracted, and $t_3$ vanishes there. From now on, $e\equiv1\pmod3$, and
\[
  w=\frac{4e-1}{3},\qquad
  I_\pm(j)=\operatorname*{Res}_{y=\pm1}\,(y-y_0)^{d_2}\,y^j\,(y^2-1)^{-w-2}\,dy\quad(j=0,1) .
\]

\begin{proposition}\label{prop:residues}
Let $e\equiv1\pmod3$, and let $(S_0,t,O,\Sigma_1,\Sigma_2,g)$ satisfy $(\mathrm{Cf}_e)$, with the notation of \cref{sec:parity} and the residues $I_\pm(j)$ of \cref{sec:residues}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:residues:a} $c_1\,I_+(1)-\lambda\,I_+(0)=0$ and $c_1\,I_-(1)-\lambda\,I_-(0)=0$.
\item\label{prop:residues:b} As a polynomial in $y_0$,
$I_+(0)\,I_-(1)-I_+(1)\,I_-(0)$ is a non-zero constant multiple of $(y_0^2-1)^{(5e+1)/3}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{prop:residues:a} We use the part of degree $d_D$ of \eqref{eq:J}. By \eqref{eq:standard}, the part of degree $2$ of $t$ is
$2c_1\alpha\rho+2(y_0c_1-\lambda)\rho^2=2\rho^2(c_1y-\lambda)$. Write the part of degree $d_D-1$ of
$g$ as $\rho^{d_D-1}\mathcal A_1(y)$ with a polynomial $\mathcal A_1$ of degree at most $d_D-1$.
As in \cref{lem:weight0}, write the leading form of $g$ as $\rho^{d_D} \mathcal Q(y)$. As in the proof of
\cref{lem:bracket}\ref{lem:bracket:a},
\[
  J\bigl(\rho^{d_D}\mathcal Q(y),2\rho^2(c_1y-\lambda)\bigr)=2\rho^{d_D}\bigl(2(c_1y-\lambda)\,\mathcal Q'-d_D\,c_1\,\mathcal Q\bigr) .
\]
The part of degree $d_D$ of $\Psi$ is $0$ \textup{(}the paragraph after \eqref{eq:standard}\textup{)}.
So the part of degree
$d_D$ of $J(g,t)=2\varepsilon\Psi$ is
\[
  2\bigl(2(c_1y-\lambda)\,\mathcal Q'-d_D\,c_1\,\mathcal Q\bigr)+3(y^2-1)\mathcal A_1'-2(d_D-1)\,y\,\mathcal A_1=0 ,
\]
after division by $\rho^{d_D}$. As $d_D-1=3w$, the last two terms, multiplied by
$(y^2-1)^{-w-1}$, are $3\,\frac{d}{dy}\bigl((y^2-1)^{-w}\mathcal A_1\bigr)$. The residues of the derivative
of a rational function vanish. Hence
\begin{equation}\label{eq:res-nu}
  \operatorname*{Res}_{y=\pm1}\,(y^2-1)^{-w-1}\bigl(2(c_1y-\lambda)\,\mathcal Q'-d_D\,c_1\,\mathcal Q\bigr)\,dy=0 .
\end{equation}
On the other hand, $2\varepsilon(y-y_0)^{d_2}=3(y^2-1)\mathcal Q'-2d_D\,y\,\mathcal Q$ by \cref{lem:weight0}, so
\begin{multline*}
  2\varepsilon\bigl(c_1I_\pm(1)-\lambda I_\pm(0)\bigr)\\
  =\operatorname*{Res}_{y=\pm1}\Bigl(3(c_1y-\lambda)\mathcal Q'\,(y^2-1)^{-w-1}
  -2d_D\,(c_1y-\lambda)\mathcal Q\,y\,(y^2-1)^{-w-2}\Bigr)dy .
\end{multline*}
In the second term, $2(w+1)\,y\,(y^2-1)^{-w-2}=-\frac{d}{dy}(y^2-1)^{-w-1}$. Integrating by parts,
which again uses that the residues of a derivative vanish, and using $w+1=(d_D+2)/3$, we get
\[
  2\varepsilon\bigl(c_1I_\pm(1)-\lambda I_\pm(0)\bigr)
  =\frac3{d_D+2}\operatorname*{Res}_{y=\pm1}\,(y^2-1)^{-w-1}
  \bigl(2(c_1y-\lambda)\,\mathcal Q'-d_D\,c_1\,\mathcal Q\bigr)\,dy ,
\]
which is $0$ by \eqref{eq:res-nu}. As $\varepsilon\ne0$, this proves \ref{prop:residues:a}.

\ref{prop:residues:b} We show that the determinant is divisible by $(1-y_0^2)^{(5e+1)/3}$ and has
degree $2(5e+1)/3$ in $y_0$, with a non-zero leading coefficient. Let
$\varrho_\pm(i)=\operatorname{Res}_{y=\pm1}y^i(y^2-1)^{-w-2}\,dy$. The
substitution $y\mapsto-y$ gives $\varrho_-(i)=(-1)^{i+1}\varrho_+(i)$. For $i\le2w+2$, the residue
at infinity is $0$, so $\varrho_+(i)+\varrho_-(i)=0$. Hence $\varrho_\pm(i)=0$ for odd
$i\le2w+2$. For $i=2w+3$, the residue at infinity is $-1$, so $\varrho_+=\varrho_-=\frac12$. In powers of $y-1$, the residue $\varrho_+(0)$
is the coefficient of $(y-1)^{w+1}$ in $\bigl(2+(y-1)\bigr)^{-w-2}$, that is,
$\varrho_+(0)=\binom{-w-2}{w+1}2^{-2w-3}\ne0$.

\emph{Divisibility.} The residue $I_+(j)$ is the coefficient of $(y-1)^{w+1}$ in
$\bigl(1-y_0+(y-1)\bigr)^{d_2}\bigl(1+(y-1)\bigr)^j\bigl(2+(y-1)\bigr)^{-w-2}$, so it is divisible by
$(1-y_0)^{d_2-w-1}$. In the same way, $I_-(j)$ is divisible by $(1+y_0)^{d_2-w-1}$. Hence the
determinant is the product of $(1-y_0^2)^{d_2-w-1}$ and a polynomial in $y_0$, and
$d_2-w-1=(5e+1)/3$.

\emph{Degree.} From $(y-y_0)^{d_2}=\sum_i\binom{d_2} i(-y_0)^{d_2-i}y^i$, we get
\[
  \bigl(I_+(j),I_-(j)\bigr)=\sum_i\binom{d_2} i(-y_0)^{d_2-i}\bigl(\varrho_+(i+j),\varrho_-(i+j)\bigr).
\]
The terms with $i+j$ even are multiples of $(1,-1)$, and those with $i+j$ odd are multiples of
$(1,1)$ and occur only for $i+j\ge2w+3$. So only the former contribute to $I_+(j)-I_-(j)$, and only
the latter to $I_+(j)+I_-(j)$. The determinant is
\[
  \tfrac12\Bigl(\bigl(I_+(0)-I_-(0)\bigr)\bigl(I_+(1)+I_-(1)\bigr)-\bigl(I_+(1)-I_-(1)\bigr)\bigl(I_+(0)+I_-(0)\bigr)\Bigr) .
\]
As polynomials in $y_0$, $I_+(0)-I_-(0)$ has degree $d_2$ with
leading coefficient $2(-1)^{d_2}\varrho_+(0)$, $I_+(1)-I_-(1)$ has degree at most $d_2-1$, $I_+(1)+I_-(1)$ has
degree $d_2-2w-2$ with leading coefficient $\binom{d_2}{2w+2}(-1)^{d_2}$, which is not $0$ because
$2w+2\le d_2$, and $I_+(0)+I_-(0)$ has degree at most $d_2-2w-3$. So the determinant has degree
$2(d_2-w-1)$ with a non-zero leading coefficient, and the polynomial in $y_0$ above is a non-zero
constant.
\end{proof}

\begin{theorem}\label{thm:no-config}
Let $e$ be a positive integer with $e\equiv1\pmod3$. There is no tuple
$(S_0,t,O,\Sigma_1,\Sigma_2,g)$ that satisfies $(\mathrm{Cf}_e)$ of \cref{def:C}.
\end{theorem}

\begin{proof}
Suppose there is one. As $y_0\ne\pm1$, the determinant of
\cref{prop:residues}\ref{prop:residues:b} is not $0$ at $y_0$. The two equations of
\cref{prop:residues}\ref{prop:residues:a} are a system of linear equations for $(c_1,\lambda)$
with this determinant. Hence $c_1=\lambda=0$, which contradicts \cref{prop:weight-one}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:proofs}

\begin{proof}[Proof of \cref{thm:main}]
Let $e\equiv1\pmod3$, and suppose that $F=(P,Q)$ is an Orevkov map with the data
$\mathfrak S(e)$. By \cref{prop:collapse}, there is a surface $\tX''\supset\Cd$ such that
$(\tX'',P,Q)$ satisfies $(\mathrm A_e)$. By \cref{thm:elliptic}, there is a tuple
$(S_0,t,O,\Sigma_1,\Sigma_2,g)$ that satisfies $(\mathrm{Cf}_e)$. This contradicts
\cref{thm:no-config}.
\end{proof}

\section{Open questions}\label{sec:open}

The following questions concern the data of the series not covered by the main result and the
other solutions of Orevkov's relations.

\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{open:two} \emph{The data $\mathfrak S(e)$ with $e\equiv2\pmod3$.} Do they occur?
\Cref{prop:collapse,thm:elliptic,thm:nonzero,prop:weight-one} hold for every $e$ prime to $3$. Only
the residues of \cref{sec:residues} need $e\equiv1\pmod3$. For $e\equiv2\pmod3$, the number
$w=(4e-1)/3$ is not an integer, so $(y^2-1)^{-w-1}$ is not a rational function, and the argument
of \cref{prop:residues}\ref{prop:residues:a} gives no equation. Computations of ranks modulo two
primes, which are not part of this paper, suggest that no tuple satisfies $(\mathrm{Cf}_e)$ for
$e\in\{2,5,8,11,14\}$. Is there an argument for all $e\equiv2\pmod3$?

\item\label{open:class} \emph{Other solutions of the relations.} The proof of \cref{thm:main} uses the data
only through the conditions $(\mathrm A_e)$ of \cref{def:N}, namely a fiber of type $\mathrm{IV}^*$ of an
elliptic fibration and three sections. Which other solutions of the relations of
\cref{prop:relations} lead to an elliptic fibration with a normal form of the critical curve as in
\cref{prop:normal}? For $e=1$, is this normal form the reduction of \cite[Theorem~8.12]{GGV} for
the degrees $(64,48)$?

\end{enumerate}

\appendix
\crefalias{section}{appendix}
\section{Computations and formalization}\label{sec:computations}

\Cref{tab:scripts} lists Python
scripts that test identities of \cref{sec:boundary,sec:plane,sec:parity}.
The scripts and the Lean files are in the public repository \cite{LeanRepo}, which also contains
the Lean files of \cite{PaperI}. The Lean files are written for Lean v4.37.0-rc1 and
Mathlib at the tag of the same name, and contain no \texttt{sorry}. Two facts on the data
$\mathfrak S(e)$ are proved in the file \texttt{Examples} in the folder
\texttt{PlaneJacobian/Orevkov}. They satisfy the relations
\eqref{eq:O9}--\eqref{eq:O15} for every $e\ge1$, by the definition \texttt{seriesIII}, which builds
a \texttt{BoundaryData} from them, and the theorem \texttt{seriesIII\_rel9}. And $3\nmid e$ is
equivalent to $\gcd(d_R,d_D)=1$ in \eqref{eq:O8}, by the theorem \texttt{seriesIII\_coprime}.

The argument of \cref{sec:parity} up to \cref{thm:no-config} is also proved in Lean, in the files \texttt{EllipticPeriod},
\texttt{EllipticResidues}, \texttt{EllipticForms} and \texttt{EllipticNormalForm} of the same
folder \textup{(}\cref{tab:lean-parity}\textup{)}. The structure \texttt{NormalForm} collects the
facts that \cref{sec:plane} proves for a tuple that satisfies $(\mathrm{Cf}_e)$, namely the form
\eqref{eq:standard} of $t$, the equation \eqref{eq:J} with $\psi$ monic of degree $e$ and
$\varepsilon,c_0\ne0$ \textup{(}\cref{prop:normal}\textup{)}, $y_0\ne\pm1$
\textup{(}\cref{sec:coords}\textup{)}, and $\deg g\le d_D$ \textup{(}\cref{lem:poly}\textup{)}. The
theorem \texttt{NormalForm.false\_of\_one\_mod\_three} states that there is no such structure for
$e=3r+1$, over any field of characteristic $0$. Without the hypothesis $c_0\ne0$, the other
hypotheses can be satisfied, for instance for $e=1$ and $e=2$, with $c_1=\lambda=\mu_2=\mu_3=s=0$,
$\psi=X^e$ and a suitable form $g$ of degree $d_D$. This is checked by solving the linear equations
for the coefficients of $g$. So the
theorem does use $c_0\ne0$. In the names of the theorems, $\mu_3=(q_1-q_2)/2$ as in
\eqref{eq:mu}, so that $\mu_3=0$ is the conclusion $q_1=q_2$ of \cref{prop:zero-root}. In the files, the coordinates
$\alpha$ and $\beta$ are named \texttt{xi} and \texttt{eta}, $\lambda$ is \texttt{l}, and $d_D$ and
$d_2$ appear as $\nu$ and $M$. Subscript digits in the names are typeset as subscripts. The
derivation of these facts from
$(\mathrm{Cf}_e)$ is not formalized, and neither are \cref{sec:elliptic} and the geometry of
\cref{sec:boundary}. In these files, the residue at $y=\pm1$ of a polynomial times a power
of $(y^2-1)^{-1}$ is the finite sum of coefficients that the expansion in powers of $y\mp1$ gives.
A form $G$ of degree $k$ in
$(\alpha,\rho)$ is represented by the polynomial $G(y-y_0,1)$, so that $G=\rho^k\mathcal A(y)$ as in
\cref{lem:bracket}. The theorems depend only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{table}[ht]
\footnotesize
\begin{tabular}{@{}p{0.50\textwidth}l@{}}
\toprule
Statement & Lean theorems\\\midrule
\cref{lem:operator} & \texttt{op\_ne\_C\_mul\_X\_pow}\\[1pt]
\cref{lem:bracket}\ref{lem:bracket:a}, \ref{lem:bracket:b} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{dehom\_jac\_t3}, \texttt{eq\_of\_jac\_t3\_eq\_zero},
\texttt{eq\_zero\_of\_jac\_t3\_eq\_zero\_of\_odd}}\\[1pt]
\cref{lem:period}: the vanishing of $\mathcal L_b$ in \cref{sec:period}; \ref{lem:period:a},
\ref{lem:period:b}, \ref{lem:period:c} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{period\_vanishes}, \texttt{Pi\_recurrence},
\texttt{Pi\_pred\_ne\_zero}, \texttt{period'\_vanishes}, \texttt{Pi'\_relation}}\\[1pt]
\cref{lem:weight0} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{NormalForm.weight0}, \texttt{Pi\_eq\_zero\_of\_op},
\texttt{NormalForm.even\_of\_y}$_0$\texttt{\_eq\_zero}}\\[1pt]
\cref{prop:symmetric}, \cref{prop:zero-root}, \cref{thm:nonzero} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{NormalForm.not\_symmetric},
\texttt{NormalForm.}$\mu_3$\texttt{\_eq\_zero}, \texttt{NormalForm.y}$_0$\texttt{\_c}$_1$\texttt{\_ne\_zero}}\\[1pt]
\cref{prop:weight-one} & \texttt{NormalForm.c}$_1$\texttt{\_l\_ne\_zero}\\[1pt]
\cref{prop:residues}\ref{prop:residues:a}, with the part of degree $d_D$ of \eqref{eq:J};
\ref{prop:residues:b} &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{NormalForm.degree\_nu\_part},
\texttt{residues\_linear}, \texttt{residue\_det}}\\[1pt]
\cref{thm:no-config}, from the normal form &
\parbox[t]{0.45\textwidth}{\raggedright \texttt{c1\_lambda\_eq\_zero},
\texttt{NormalForm.false\_of\_one\_mod\_three}}\\
\bottomrule
\end{tabular}
\caption{Statements of \cref{sec:parity} and their formal counterparts, in the namespace
\texttt{PlaneJacobian.Orevkov.Elliptic}.}\label{tab:lean-parity}
\end{table}

Part of the arithmetic of \cref{sec:boundary} is proved in Lean for every $e\ge1$, in the file
\texttt{SeriesBoundary} of the same folder, without the condition $3\nmid e$. The names below are
in the namespace \texttt{PlaneJacobian.Orevkov.SeriesII}. The theorems \texttt{range\_fan} and
\texttt{contraction\_VD} are the identities between vectors in the proof of
\cref{lem:range}\ref{lem:range:second} and in the rows over $V_D$ of \cref{tab:contraction}. The
theorem \texttt{blowdown} is Step~2 of the proof of \cref{prop:collapse}. Its input is the
intersection numbers of the curves of \cref{fig:series-xprime} that are contracted or meet a
contracted curve, for an arbitrary value of $\tD^2$. The chains $\check\Theta_i''$, $\check\Theta_i'$,
$\check\Sigma_i$ meet no contracted curve and are left out. The curves are contracted in the order of
\cref{tab:blowdown}, by the rule for the intersection numbers in the proof. Each of them is a
$(-1)$-curve just before its contraction and meets the image of $\tD$ with the multiplicity in the
table, and at the end $\check\Theta_0^2=-2$ and $\check\Theta_0\cdot\check R_0=3e+1=d_2$. That the boundary of $\tX'$ is the
configuration of \cref{fig:series-xprime} is not formalized.

\begin{table}[ht]
\small
\begin{tabular}{@{}l@{\quad}p{0.53\textwidth}@{}}
\toprule
Script & What it computes\\\midrule
\texttt{boundary\_graph\_general\_e.py} & the fans and lattices of \cref{lem:range,lem:lattices}
and the boundary curves in the proof of \cref{prop:collapse}, with $e$ as a symbol, and a
comparison with a direct construction for the $27$ values $e\le40$ prime to $3$ \textup{(}part
of it is proved for all $e\ge1$ in the Lean file \texttt{SeriesBoundary} above\textup{)}\\[3pt]
\texttt{plane\_model.py} & the Weierstrass model of the rational elliptic surface and its
coordinates on the plane, as polynomial identities over $\mathbb Q$ \textup{(}a check of the
model, not of the identities of \cref{prop:plane}\textup{)}\\[3pt]
\texttt{critical\_curve\_normal\_form.py} & the identities of \cref{lem:branch,lem:T}, modulo a
prime with pseudo-random parameters, \cref{lem:operator} for $k\le60$ and even $j\le k+1$, and
\cref{prop:residues}\ref{prop:residues:b} for $e\le31$, over $\mathbb Q$ \textup{(}the last two
are proved in Lean for all values, \cref{tab:lean-parity}\textup{)}\\
\bottomrule
\end{tabular}
\caption{The scripts, in the folder \texttt{scripts} of the repository, and what they compute.}
\label{tab:scripts}
\end{table}

\end{document}